\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,needspace,microtype,fancyhdr}
\usepackage[margin=28mm,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{xcolor}
\definecolor{petrol}{RGB}{6,81,92}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf,position=top,skip=7pt]{caption}
\usepackage[colorlinks=true,linkcolor=petrol,citecolor=petrol,urlcolor=petrol,
 bookmarksnumbered=true,unicode=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Feedback, Single Jumps and Complete Moment Convergence under Mean Uncertainty},
 pdfauthor={Sen Zhang},pdfsubject={Complete moment convergence under mean uncertainty},
 pdfkeywords={Complete moment convergence, Mean uncertainty, Feedback, Choquet integral, Large jumps, Convex sets}}
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{3.25pt}\@dottedtocline{1}{0em}{1.9em}{#1}{#2}}
\makeatother
\hypersetup{bookmarksdepth=2}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\V}{\mathbb V}
\newcommand{\Ch}{C_{\V}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\stephead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\title{Feedback, Single Jumps and Complete Moment Convergence under Mean Uncertainty}
\author{Sen Zhang}
\date{1 January 2027}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\footnotesize\sffamily\color{petrol} PREPRINT\quad$\cdot$\quad VERSION 2\quad$\cdot$\quad 1 JANUARY 2027\par}
  \vspace{12pt}
  {\LARGE\bfseries Feedback, Single Jumps and Complete Moment\\[3pt]
  Convergence under Mean Uncertainty\par}
  \vspace{12pt}
  {\large Sen Zhang\par}
  \vspace{4pt}
  {\small Nanjing University of Industry Technology\\
  No.\ 1 Yangshan North Road, Nanjing, Jiangsu, China\\[2pt]
  \href{mailto:szhang@niit.edu.cn}{szhang@niit.edu.cn}
  \enspace$\cdot$\enspace
  \href{https://orcid.org/0009-0009-4331-3465}{ORCID 0009-0009-4331-3465}\par}
\end{center}
\begin{abstract}
Can feedback change the summability of expected excesses
when the available increment laws stay fixed? We study the distance
of a partial sum from its set of possible means. For harmonic weights
and boundaries $\varepsilon n^\alpha$, $1/2<\alpha<1$, three scalar
tail tests classify terminal and maximal excesses for both upper
expectations and Choquet integrals. We compare feedback, independent
products and independent and identically distributed (i.i.d.) draws
from one law per horizon. Even with three generators, feedback can
turn a convergent terminal upper-expectation series into a divergent
one. If the terminal i.i.d.\ upper-expectation series converges with
an extra logarithmic weight, the maximal feedback Choquet series
converges with harmonic weights alone. This order is sharp for
three generators. A second logarithmic threshold governs
how many distinct laws per horizon recover the convergence criterion
for the maximal upper-expectation series under unrestricted independent
sampling. Its sharpness requires infinitely many generators.
In finite dimensions we reduce all twelve series to deterministic
single-jump tests. For harmonic weights and sublinear boundaries,
a fixed finite set of projections decides convergence for every
family with a prescribed mean set if and only if that set is
a polytope. Even on a ball, uniform convergence of the strongest
projected series can coexist with divergence of the weakest
vector series.
\end{abstract}

\medskip
\begingroup\small
\par
\endgroup

\begingroup\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let $\cD$ be a weakly compact convex family of increment laws on
$\R^d$ satisfying the first-moment condition \eqref{eq:first-tail}.
Let $\Theta$ be the set of their means, $S_j=X_1+\cdots+X_j$ and
$\Delta_j=\operatorname{dist}(S_j,j\Theta)$. At a fixed horizon $n$,
one can use one law throughout, prescribe a list of independent
draws, or choose each law after observing the previous draws.
We study how this choice affects convergence of the series
\begin{equation}\label{eq:intro-series}
 \sum_{n\ge1}\frac1n\sup_P E_P(\Delta_n-\eps n^\alpha)_+,
 \qquad \eps>0,\quad \tfrac12<\alpha<1.
\end{equation}
The supremum is taken anew at each horizon. We also ask what
changes if a path is charged for its largest distance
$M_n=\max_{j\le n}\Delta_j$, or if each tail probability is
optimized separately before integration.

\subsection{How the sampling rule affects convergence}

Consider the convex hull of the point masses at zero and one and
a law of mean $1/2$ supported in $(-\infty,1]$ with
$P(X<-y)\asymp y^{-2}(\log y)^{-\beta}$. Here $\Theta=[0,1]$ and
$\Delta_j=(-S_j)_+$. With the supremum taken over independent products
chosen in advance, \eqref{eq:intro-series} converges exactly when $\beta>1$.
If choices can depend on the past, it converges exactly when $\beta>2$.
For the running maximum both rules require $\beta>2$
(Example~\ref{ex:three}). For instance, $\beta=3/2$ separates the
terminal criteria. The heavy-tailed law combines a risk of large loss with a
positive mean. After such a loss a
feedback rule can switch to zero, preserving the deficit. A maximum
already records the loss at the time it occurs.

The second separation concerns independent draws alone.
In Example~\ref{ex:pair} keep the point masses at zero and one.
For each sufficiently large $k$, add a two-point law of mean
$A_k^{-s}$ with mass $A_k^{-(2+\kappa)}(\log A_k)^{-3/2}$
at $-2A_k$, where $A_k=2^k$ and $0<\kappa<1/\alpha-1$.
At $s=\kappa$ the maximal upper expectation series converges when
each horizon can use its own i.i.d.\ law. It diverges for unrestricted
independent products. Changing $s$ to $\kappa/2$ moves only the atom
inside $[0,1]$, leaving its mass fixed, and restores convergence under
every rule. The two families have the same
restrictions of their laws to $\R\setminus[0,1]$, the same radial
tail envelope and the same endpoint laws. The missing information
is the mean of the particular law that produces an outward jump.

\subsection{Three scalar tests and a vector criterion}

On the line $\Theta$ is an interval. For a jump of height $y$
beyond a given endpoint, let $Q(\nu,y)$
be its tail probability and let $\delta(\nu)$ be the distance of
the mean of $\nu$ from that endpoint. Put $a=\eps n^\alpha$.
The three tests in Theorem~\ref{thm:scalar} sum the following
quantities over horizons and over the two sides, with the factor
$1/n$ already included.
\begin{align}
 J(a,n)&=\sup_\nu\int_{a+n\delta(\nu)}^\infty Q(\nu,y)\,dy,
 \label{eq:product-profile}\\
 H(a,n)&=\frac1n\sup_\nu\int_a^\infty
        Q(\nu,y)\min\{n,y/\delta(\nu)\}\,dy,\label{eq:iid-profile}\\
 K(a,n)&=\frac1n\int_a^\infty\sup_\nu
        \bigl[Q(\nu,y)\min\{n,y/\delta(\nu)\}\bigr]\,dy .
 \label{eq:feedback-profile}
\end{align}
We use $y/0=\infty$. For the terminal distance an independent product pays for drift
over the whole horizon. For the maximum, a jump of size $y$ can
remain useful for about $y/\delta$ trials. The distinction between
$H$ and $K$ is whether a single law must cover all heights. The
inequalities $J\le H\le K$ hold pointwise. The examples above make
the corresponding implications for finiteness strict.

The main difficulty is to recover the summability criterion
$\cK_\eps$ for terminal upper expectations under feedback.
The laws approximating the supremum in $K$ may vary with height.
For each side and horizon we construct one plan that allocates
trials to selected dyadic levels and switches to an endpoint-mean
law at the first target jump. The schedule controls both the
number of trials and the accumulated mean deficit. Its lower bound
covers only the selected levels. Summing with harmonic weights
and regrouping by height recovers the full criterion. For the
running maximum the independent schedule already records the peak,
so no switch is needed. For the i.i.d.\ maximum under upper
expectation, one law must serve at every step and every height.
This keeps the supremum in $H$ outside the integral.
The argument yields two different sharp logarithmic bounds.
Theorem~\ref{thm:transfer} determines which weights on the terminal
i.i.d.\ series force convergence of the maximal feedback Choquet
series. Theorem~\ref{thm:number} determines how many distinct laws
an independent product needs to recover the unrestricted maximal
criterion. Three generators suffice for sharpness of the first
bound. For finitely generated families, one law per horizon already
gives the unrestricted convergence criterion for the maximal
upper-expectation series under independent sampling.

In finite dimensions, the effect of a jump depends on a translate
of the mean set. Theorem~\ref{thm:plans} expresses each path
criterion in terms of single-jump tail sums optimized over
deterministic lists of laws. The relevant translate uses the
prefix up to the jump for feedback and for maxima. It uses the
whole list for an independent terminal sum. This reduction works
for a range of power weights. Only the harmonic weight admits both
scalar separations in this range (Corollary~\ref{cor:power}).
For harmonic weights and $1/2<\alpha<1$, Theorem~\ref{thm:projection}
characterizes the mean sets for which a fixed finite list of directions
suffices for every family with that mean set. For nonpolytopes,
the direction responsible for divergence can move
with the horizon even when every law has a smooth density relative
to the affine hull. Proposition~\ref{prop:faces} gives a sufficient
condition for a specified family and the sharp scale of its mean
deficit.

\subsection{Relation to earlier results}

The probability series of \citet{BaumKatz65} measure rates in the
strong law. At normalization $n^\alpha$ the corresponding
positive-excess series has weight $n^{\alpha(p-1)-2}$
\citep[Theorem 2.5]{Chow88}. We study the critical relation
$\alpha(p-1)=1$. The exponent $(p\alpha-1)/\alpha$ of the largest
boundary excess in \citet[Section 5]{ChowLai75} then equals one.
At $\alpha=1$, for a single integrable i.i.d.\ law of mean zero,
Spitzer's identity \citep[Theorem 3.1]{Spitzer56}, differentiated
at the origin and applied to $X_i-\eps$, gives by monotone convergence
\[
 \sum_{n\ge1}n^{-1}E(S_n-\eps n)^+
       = E\sup_{n\ge0}(S_n-\eps n).
\]
Finiteness is equivalent to $E[(X_1^+)^2]<\infty$ by
\citet[Theorems 5 and 6]{KieferWolfowitz56} and
\citet[Theorem 5]{ChowLai75}.
Drift shifts also appear in fixed-law boundary-crossing asymptotics
\citep{FossPalmowskiZachary05}. Here the law determines the drift
and the tail simultaneously.

The centered single-law maximal case is included in
\citet[Theorem 3.1 and Corollary 3.3]{ZhangZhuHou26}. In their
notation take $p_0=1/\alpha$, $q_0=1+1/\alpha$ and moment order one.
The weight on the unnormalized excess is then
$n^{q_0/p_0-2-1/p_0}=n^{-1}$.
To pass between their truncated first moments and positive excesses,
use, for $a>0$ and $x\ge0$,
\[
 (x-a)_+\le x\one_{\{x>a\}},\qquad
 a\one_{\{x>2a\}}\le x\one_{\{x>2a\}}\le 2(x-a)_+ .
\]
Thus convergence at all positive thresholds gives the same
moment test in that special case.

\medskip
\noindent\textbf{Overlap with the companion preprint.}
In \emph{Banach-valued strong laws under sublinear expectations:
critical exponents and endpoint geometry} (S.~Zhang,
\href{https://hexagonmath.org/2612.12939v1}{Hexagon 2612.12939v1},
2026, Sections~9--11), the author studies the role of the geometry
of the ambient space. The two papers share the three sampling
classes, the two orders of optimization and integration, and a
lower bound based on a jump of linear size. For harmonic weights
in finite dimensions, their criteria agree for a common mean.
At the linear boundary the companion theorem also gives the
harmonic criterion for arbitrary mean sets by a change of
threshold. Section~\ref{sec:common} makes both comparisons explicit.
All section and theorem numbers cited from the companion preprint
refer to its first version.
The \href{https://hexagonmath.org/2612.12939v2}{second version}
focuses on strong laws and maximal probabilities and leaves the
treatment of complete moment convergence in the first version.

For different means and $1/2<\alpha<1$, centering each draw still
gives a sufficient moment condition, but can lose necessity.
In Example~\ref{ex:three} with $\beta>2$, all twelve series converge
even though the radial Choquet moment of order $1+1/\alpha$ is
infinite. The tests here retain the mean deficit of the law
producing each jump. This dependence gives the two logarithmic
thresholds and leads to a geometric question about the mean set.

\medskip
\noindent\textbf{Selected results under sublinear expectations.}
The comparison below records the statistic and the condition on the
means or the order of independence relevant to this paper.
Each result retains its own capacity and moment assumptions.

\smallskip
\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Work & Quantity & Scope of comparison\\
\midrule
\citep{FengZeng22,WangWang23} & Maximal probabilities with harmonic weights & Equal zero means and continuous capacity\\
\citep[Theorem 1(ii)]{HuYang26} & Terminal probabilities & Deviations from a mean interval\\
\citep{Feng23,FengHuang25} & Maximal Choquet moments & Equal-mean sufficiency at the harmonic excess weight\\
\citep{FengPan26} & Maximal weighted sums & Each variable independent of those that follow it\\
This paper & Terminal and maximal excesses & Mean interval, forward feedback and two product classes\\
\bottomrule
\end{tabularx}
\endgroup
\medskip

The distinction between probabilities and excesses matters even
at a fixed boundary. Division of the excess by $\eps n^\alpha$
bounds the indicator at twice the threshold. Recovering the
expected excess requires an integral over all higher levels.
For the equal-mean comparison use Theorem~3.2 of each of
\citep{Feng23,FengHuang25}. Take
$p=1+1/\alpha$ and constant slowly varying factor, with unit
coefficients and $\delta=1$ in \citet{FengHuang25}. The power
$p\alpha-2-\alpha$ then equals $-1$. The endpoint probability
bounds in \citet[Theorem 3.1]{Feng23} allow unequal means.

\citet[Theorems 3.1 and 3.2]{XuCheng21}
give complete moment criteria for weighted sums with both means zero.
Under a zero upper mean and additional dependence and moment
conditions, \citet[Theorem 3.2]{XuWang26} obtain one-sided Choquet
bounds for the maximum of \emph{suffix} sums of a moving average.
In the setting of rowwise arrays, \citet{WangWangHuang26} study
complete moment convergence for weighted sums under negative
dependence and sublinear expectations. \citet{PanFeng26} consider
maximal weighted sums of arrays.
We use prefixes under the forward kernel model of \citet{GuoLi25}.
Remark~\ref{rem:peng} specifies its relation to abstract sublinear
expectations.

For vector sample means, \citet{FangPengShaoSong19} obtained a
mean-square distance bound of order $1/n$ when the mean set is a
polytope. \citet[Theorem 3.2]{LiHu26} obtained this order without
the polytope assumption. Under the moment and representation
hypotheses of those results, rescaling gives an $O(n)$ bound for
the expected squared distance of the sum. The first-tail condition
\eqref{eq:first-tail} alone does not imply such a bound. Even
with this bound, using $(z-a)_+\le z^2/(4a)$ for $a>0$
gives only $O(n^{-\alpha})$ for the harmonically weighted
expected terminal excess. Theorem~\ref{thm:projection} asks when
a finite set of unit directions determined solely by the mean set
decides summability for every family with that mean set.

For bounded independent vectors, N.~Seyoum
(\emph{Exponential concentration inequalities for independent
random vectors under sublinear expectations},
\href{https://arxiv.org/abs/2602.21465v1}{arXiv:2602.21465v1},
2026) obtains exponential concentration under a regular sublinear
expectation. Our setting allows unbounded increments. For i.i.d.\ regularly
varying vectors, \citet{HultEtAl05} describe the contribution of a
single large jump to functional large deviations. Our deterministic
plan tests require no regular variation and retain the choice of
the increment laws.

Section~\ref{sec:model} states the results. Sections~\ref{sec:upper}--\ref{sec:independent}
prove the classification, and Section~\ref{sec:reform} proves the
two logarithmic bounds and the moment criteria. Section~\ref{sec:examples} gives
the separations. Section~\ref{sec:polytope} proves the vector
criterion and examines its relation to projection tests.

\section{Model and main results}
\label{sec:model}

Let $\cD$ be a nonempty convex weakly compact family of probability
measures on $\R^d$, with
\begin{equation}
\label{eq:first-tail}
 \int_0^\infty \overline F(t)\,dt<\infty,\qquad
 \overline F(t)=\sup_{\nu\in\cD}\nu(\norm{x}>t).
\end{equation}
Throughout, $\norm{\cdot}$ is the Euclidean norm. Equip $\cD$ with the Borel structure of the weak topology, and let
$X_i$ denote the coordinate maps. A strategy over horizon $n$ consists
of Borel maps from $(\R^d)^{i-1}$ to $\cD$ for $1\le i\le n$.
Evaluation on Borel sets makes these maps probability kernels.
The induced law on $(\R^d)^n$ is obtained by iterating these kernels.
For Borel events and nonnegative Borel payoffs of the first $n$ coordinates put
\[
 \V(A)=\sup_P P(A),\qquad \mathbb E^*Z=\sup_P E_P Z,\qquad
 \Ch(Z)=\int_0^\infty \V(Z>t)\,dt,
\]
where the suprema range over all such laws. Every finite strategy
can be continued, so these definitions are consistent across horizons.
The optimizing strategy may depend on the horizon and the payoff.
In the Choquet integral it may also depend on the level.
The layer-cake representation gives $\mathbb E^*Z\le\Ch(Z)$.
For completeness, the first-tail assumption yields
\[
 \sup_{\nu\in\cD}\int_{\{\norm x>b\}}\norm x\,d\nu
 \le b\overline F(b)+\int_b^\infty\overline F(t)\,dt\longrightarrow0 ,
\]
since $b\overline F(b)\le2\int_{b/2}^b\overline F(t)\,dt$.
The mean set $\Theta=\{\int x\,\nu(dx):\nu\in\cD\}$ is compact
and convex. Indeed, cutting off the identity continuously outside growing balls
gives continuous mean maps converging uniformly on $\cD$. Convexity
follows by mixing.
Write $\rho_K$ for Euclidean distance to a closed nonempty set $K$ and put
\[
 S_j=\sum_{i=1}^j X_i,\qquad
 \Delta_j=\rho_{j\Theta}(S_j),\qquad M_n=\max_{0\le j\le n}\Delta_j,
 \qquad S_0=0,\quad \Delta_0=0 .
\]
For $1/2<\alpha\le1$, $\eps>0$, $Z_n\in\{\Delta_n,M_n\}$, and
$\mathcal I\in\{\mathbb E^*,\Ch\}$, consider
\begin{equation}
\label{eq:cm}
 \sum_{n\ge1}\frac1n\mathcal I\bigl((Z_n-\eps n^\alpha)_+\bigr).
\end{equation}
For any $\theta_0\in\Theta$, the pathwise bound
$M_n\le\sum_{i=1}^n\norm{X_i-\theta_0}$ follows by comparing $S_j$
with $j\theta_0$ at each $j\le n$. A union bound at threshold $t/n$
for the summands and \eqref{eq:first-tail} then give
$\Ch(M_n)<\infty$ for each fixed $n$, so each term of \eqref{eq:cm}
is finite.

Suppose $d=1$ and write $\Theta=[\ell,u]$, allowing $\ell=u$.
For a law $\nu\in\cD$ define
\[
\begin{array}{lll}
 Y_+(x)=x-u, & \delta_+(\nu)=u-\int x\,\nu(dx), & Q_+(\nu,a)=\nu(Y_+>a),\\[2pt]
 Y_-(x)=\ell-x, & \delta_-(\nu)=\int x\,\nu(dx)-\ell, & Q_-(\nu,a)=\nu(Y_->a).
\end{array}
\]
We call $Q_\sigma(\nu,\cdot)$ the outward tail and $\delta_\sigma(\nu)$
the mean deficit of $\nu$ on side $\sigma$. All deficits lie in
$[0,\bar\delta]$, where $\bar\delta=\max\{1,u-\ell\}$.
For $a,t>0$ and $\sigma\in\{+,-\}$ put
\begin{equation}
\label{eq:profile}
 \Psi_\sigma(a,t)=\sup_{\nu\in\cD}
       Q_\sigma(\nu,a)\min\{t,a/\delta_\sigma(\nu)\},
 \qquad a/0=\infty.
\end{equation}
The profile also has a representation by a constraint on the mean.
\begin{equation}
\label{eq:mean-layer}
 \Psi_\sigma(a,t)=
 t\sup_{\nu\in\cD:\,\delta_\sigma(\nu)\le a/t}Q_\sigma(\nu,a).
\end{equation}
Every feasible law contributes $tQ_\sigma(\nu,a)$ to
\eqref{eq:profile}. A law with $\delta_\sigma(\nu)>a/t$ can be
mixed with an endpoint-mean law, using weight
$a/(t\delta_\sigma(\nu))$ on $\nu$. The mixture is feasible and
its outward tail is at least that weight times $Q_\sigma(\nu,a)$.
This proves \eqref{eq:mean-layer}.
For fixed $a$, $\Psi_\sigma$
is nondecreasing and $1$-Lipschitz in $t$ and satisfies
$\Psi_\sigma(a,ct)\le c\Psi_\sigma(a,t)$ for $c\ge1$.
Moreover, $\Psi_\sigma(a,t)/t$ is nonincreasing in $t$.
For fixed $t$, $\Psi_\sigma(a,t)/a$ is nonincreasing in $a$.
These facts follow termwise in \eqref{eq:profile} and also give joint
Borel measurability by approximating the second variable on rational meshes.

For the independent class we use the subscripts $\mathrm{prod}$
and $\mathrm{iid}$ on $\V$ and $\mathbb E^*$ to indicate, respectively,
the suprema over all $\nu_1\otimes\cdots\otimes\nu_n$ and over
$\nu^{\otimes n}$, with every factor in $\cD$. The corresponding
Choquet integrals use these restricted capacities. For example,
$C_{\V_{\mathrm{iid}}}$ optimizes over $\nu$ separately at each
height. In contrast, $\mathbb E^*_{\mathrm{iid}}$ uses one choice
of $\nu$ for the whole payoff. Both choices may depend on $n$.

For $\sigma=+,-$, add the subscript $\sigma$ to
\eqref{eq:product-profile}--\eqref{eq:feedback-profile}, using
$Q_\sigma$ and $\delta_\sigma$ throughout. In particular
$K_\sigma(a,n)=n^{-1}\int_a^\infty\Psi_\sigma(y,n)\,dy$.
For $L=J,H,K$ write
\begin{equation}\label{eq:tests}
 \mathcal L_\eps(\cD)=
 \sum_{\sigma\in\{+,-\}}\sum_{n\ge1} L_\sigma(\eps n^\alpha,n),
 \qquad \mathcal L=\mathcal J,\mathcal H,\mathcal K,\ \text{respectively}.
\end{equation}
Each summand is finite by \eqref{eq:first-tail}. For fixed $\nu$,
$y\ge a+n\delta(\nu)$ implies $\min\{n,y/\delta(\nu)\}=n$,
giving the first inequality in
\begin{equation}\label{eq:order}
 J_\sigma(a,n)\le H_\sigma(a,n)\le K_\sigma(a,n).
\end{equation}
The second follows by moving the supremum inside the integral.
All three functions are nonincreasing in each of $a,n$, since
$n^{-1}\min\{n,y/\delta\}=\min\{1,y/(n\delta)\}$.
Thus finiteness of each test is independent of $\eps>0$.
Indeed, if $0<\eps\le\eps_0$ and
$m=\lfloor(\eps/\eps_0)^{1/\alpha}n\rfloor\ge1$, then
$L_\sigma(\eps n^\alpha,n)\le L_\sigma(\eps_0m^\alpha,m)$,
and $n\mapsto m$ has bounded multiplicity.

\Needspace{14\baselineskip}
\begin{table}[!ht]
\caption{Necessary and sufficient tests for \eqref{eq:cm}. An entry
means finiteness of the indicated series in \eqref{eq:tests}.
Every choice of laws may depend on the horizon.}
\label{tab:criteria}
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
&\multicolumn{2}{c}{Terminal $\Delta_n$}&\multicolumn{2}{c}{Maximum $M_n$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Selection of laws & $\mathbb E^*$ & Choquet & $\mathbb E^*$ & Choquet\\
\midrule
Feedback & $\cK_\eps$ & $\cK_\eps$ & $\cK_\eps$ & $\cK_\eps$\\
Independent product & $\mathcal J_\eps$ & $\cK_\eps$ & $\cK_\eps$ & $\cK_\eps$\\
One i.i.d.\ law per horizon & $\mathcal J_\eps$ & $\cK_\eps$ & $\mathcal H_\eps$ & $\cK_\eps$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Classification]\label{thm:scalar}
In the scalar model with \eqref{eq:first-tail} and $1/2<\alpha<1$,
each series \eqref{eq:cm}, with the indicated choice of path laws,
converges if and only if the corresponding test in
Table~\ref{tab:criteria} is finite. Convergence at one positive
threshold implies convergence at every positive threshold in the
same cell. The implications
\[
 \cK_\eps<\infty\ \Longrightarrow\
 \mathcal H_\eps<\infty\ \Longrightarrow\ \mathcal J_\eps<\infty
\]
are both strict over this class of families.
\end{theorem}

In the last row the maximum under one fixed law is integrated
before the supremum is taken, giving $\mathcal H_\eps$.
The Choquet columns permit reoptimization at every height, even
for a terminal i.i.d.\ product. Their common test is $\cK_\eps$.
Sections~\ref{sec:lower} and~\ref{sec:independent} recover the
same summability criterion for the independent maximum and
the feedback terminal upper expectation. The lower bounds use
one plan per side and horizon.

The terminal upper expectation for independent copies of one law
is the smallest quantity in Table~\ref{tab:criteria}. The largest
is the maximal Choquet integral under feedback. The next theorem
asks which additional weights on the former guarantee convergence
of the latter for every family.

\begin{theorem}[Sharp logarithmic transfer]\label{thm:transfer}
Fix $1/2<\alpha<1$. Let $w_n\ge0$ be nondecreasing with
$w_n=O(n^b)$ for some $b\ge0$. The implication
\begin{align}
 &\sum_{n\ge1}\frac{w_n}n
 \mathbb E^*_{\mathrm{iid}}\bigl((\Delta_n-\eps n^\alpha)_+\bigr)
 <\infty \quad\text{for some $\eps>0$} \notag\\
 &\hspace{12mm}\Longrightarrow\
 \sum_{n\ge1}\frac1n\Ch\bigl((M_n-\eta n^\alpha)_+\bigr)
 <\infty \quad\text{for every $\eta>0$} \label{eq:transfer}
\end{align}
holds for every scalar family in the model if and only if
$\liminf_{n\to\infty} w_n/\log n>0$.
If the lower limit is zero, a family generated by three laws
satisfies the premise even for independent products at every
positive threshold, while the feedback terminal upper-expectation
series diverges at every positive threshold.
\end{theorem}

In particular, every nonnegative sequence $w_n=o(\log n)$,
including nonmonotone sequences, admits such a counterexample.
Apply the theorem to $\max_{j\le n}w_j=o(\log n)$.

A different way to strengthen independent sampling is to allow
several laws within the same horizon. For an integer $m\ge1$ write
$\mathbb E^*_{[m]}$ for the supremum over independent products
$\nu_1\otimes\cdots\otimes\nu_n$ with
$\#\{\nu_1,\ldots,\nu_n\}\le m$. We count distinct probability
laws, regardless of the number of times one switches between them.

\Needspace{10\baselineskip}
\begin{theorem}[Number of distinct laws]\label{thm:number}
Fix $1/2<\alpha<1$. Let $(m_n)$ be a nondecreasing sequence of
positive integers. The equivalence
\begin{equation}\label{eq:number}
 \sum_{n\ge1}\frac1n
 \mathbb E^*_{[m_n]}\bigl((M_n-\eps n^\alpha)_+\bigr)<\infty
 \quad\Longleftrightarrow\quad \cK_\eps<\infty
\end{equation}
holds for every scalar family in the model and every $\eps>0$
if and only if
$\liminf_{n\to\infty}m_n/\log n>0$. If the lower limit is zero,
there is a family for which the left side holds at every positive
threshold and the right side fails at every positive threshold.
For bounded $(m_n)$ the exact test is $\mathcal H_\eps<\infty$.
\end{theorem}

Both logarithmic bounds are worst-case statements. In particular,
for a family generated by finitely many laws, one law per horizon
already gives the full maximal criterion
(Proposition~\ref{prop:finite}).

\begin{remark}[Summability and individual terms]\label{rem:values}
The common Choquet test does not imply equality of the Choquet
integrals. Let $\cD=\operatorname{conv}\{\delta_0,\delta_1,\nu\}$,
where $\nu$ assigns masses $(1,2,13)/16$ to $-4,-1,1$. Its mean is
$7/16$ and $\Theta=[0,1]$. Every draw is supported on the common
set $\{-4,-1,0,1\}$, so $S_2$ is integer-valued and at most two.
Thus $\{\Delta_2>x\}=\{S_2<0\}$ almost surely
for $0<x<1$ under every admissible law. Its probability is separately linear in the two
product factors. Among the nine generator pairs the maximum is
$48/256$, attained by $\nu\otimes\delta_0$ (the pair $\nu,\nu$
gives $35/256$). Use $\nu$ first, then $\delta_0$ after a negative
draw and $\nu$ otherwise. The probability is $3/16+(13/16)(1/16)=61/256$. By inclusion at all
other heights, the difference of the terminal Choquet excesses at
$0<a<1$ is at least $13(1-a)/256$. All the series converge by
boundedness of the increments and Theorem~\ref{thm:scalar}.
\end{remark}

\begin{remark}[Sublinear expectations]
\label{rem:peng}
Put $\widehat{\mathbb E}[\varphi]=\sup_{\nu\in\cD}\int\varphi\,d\nu$.
In the framework of \citet{Peng19}, a sequence is independent and
identically distributed under a sublinear expectation if each
$X_{i+1}$ has the distribution of $X_1$ and is independent of
$(X_1,\ldots,X_i)$. In other words,
$\widehat{\mathbb E}[\varphi(X_1,\ldots,X_{i+1})]
=\widehat{\mathbb E}[\phi(X_1,\ldots,X_i)]$ with
$\phi(x)=\widehat{\mathbb E}[\varphi(x,X_{i+1})]$. For bounded
Lipschitz $\varphi$ on $(\R^d)^n$, these relations determine
$\widehat{\mathbb E}[\varphi(X_1,\ldots,X_n)]$ by backward
induction, and the value equals $\sup_PE_P\varphi(X_1,\ldots,X_n)$
over the laws induced by strategies. Indeed, conditioning on the
past shows that no strategy exceeds the iterated value. Conversely,
$\cD$ is compact and metrizable, each backward iterate is bounded
and Lipschitz, and $\nu\mapsto\int\phi(x,y)\,\nu(dy)$ is continuous.
Choosing at each step the first member of a countable dense subset
of $\cD$ that is optimal up to $\eta>0$ gives Borel strategies
within $n\eta$ of the iterated value. Thus $\mathbb E^*$ extends the
sublinear expectation of such an i.i.d.\ sequence from bounded
Lipschitz cylinder functions to nonnegative Borel payoffs at each
finite horizon. In dimension one the mean set is
$[-\widehat{\mathbb E}[-X_1],\widehat{\mathbb E}[X_1]]$ since
$\cD$ is given and \eqref{eq:first-tail} ensures uniform integrability.
For an abstract sublinear expectation, using our criteria would
require a suitable representation and an identification of the
capacities and unbounded expectations. We make no such extension here.
\end{remark}

\subsection{The two time scales}\label{sec:heuristics}
A height $A$ can contribute for horizons up to order $A^{1/\alpha}$.
For a law with fixed deficit $\delta>0$, the expected inward
displacement reaches $A$ after $A/\delta$ uses. Ignoring centered
fluctuations for the moment, the number of useful trials is therefore
of order $\min\{n,A/\delta\}$. The time integral for a fixed law,
when $1\le A/\delta\le T=A^{1/\alpha}$, is exactly
\[
 \int_1^T\min\{t,A/\delta\}\frac{dt}t
   =\frac A\delta-1+\frac A\delta\log\frac{T\delta}{A}.
\]
Multiplication by $A Q(\nu,A)$ gives a term of order
$A^2\log A\,Q(\nu,A)$ for fixed $\delta>0$. For zero deficit the
time integral is $T-1$, giving order $A^{1+1/\alpha}Q(\nu,A)$.
When the law can change with the height, neither calculation alone
decides convergence. The upper bound below controls fluctuations
uniformly, and the lower bound allocates trials to several
selected heights within a single horizon.

The restriction $\alpha>1/2$ is essential. For the single law
$N(0,1)$ at $\alpha=1/2$, the terminal series equals
$E(\abs Z-\eps)_+\sum_n n^{-1/2}=\infty$ with $Z$ standard normal.
The formal test $\cK_\eps$ is finite, since its sum is at most
$2\eps^{-2}\int_0^\infty y^2P(Z>y)\,dy$. At the other endpoint,
$\alpha=1$, the logarithmic window collapses. We give the resulting
criterion in Corollary~\ref{thm:linear}.

\section{A maximal bound under feedback}
\label{sec:upper}

Throughout Sections~\ref{sec:upper}--\ref{sec:examples} we work in
one dimension with $1/2<\alpha<1$ unless specified otherwise.
Constants in bounds may change from line to line. We write
$f\asymp g$ if each function is bounded by a fixed multiple of
the other in the indicated range.

\subsection{A dyadic form of the strongest test}

Write $A_k=2^k$ and $T_k=A_k^{1/\alpha}$. For $f(t)=t^p$ with
$p>0$ or $f(t)=t^2\log(1+t)$, and any $\gamma>0$,
\begin{equation}
\label{eq:dyadic}
 \Ch(f(\abs{X_1}))<\infty
 \quad\Longleftrightarrow\quad
 \sum_{k\ge1} f(A_k)\overline F(\gamma A_k)<\infty .
\end{equation}
Indeed, the left side concerns $\int_0^\infty\overline F(t)\,df(t)$
by layer cake. On $[A_k,2A_k]$ the mass of $df$ is comparable to
$f(A_k)$, and the tail lies between its two endpoint values.
For fixed $\gamma$, the rescaled tail is bracketed by two
fixed shifts of the dyadic sequence. The same argument applies to any bounded
nonincreasing tail envelope.

To recover the series criterion $\cK_\eps$, we first sum over
the horizons at which a given height is accessible. Put
\begin{equation}\label{eq:criterion}
 \mathcal G_\alpha(\cD)=\sum_{\sigma\in\{+,-\}}\sum_{k\ge1}
 A_k\int_1^{T_k}\Psi_\sigma(A_k,t)\,\frac{dt}{t}.
\end{equation}

\begin{lemma}\label{prop:shape}
For every $\eps>0$, $\cK_\eps<\infty$ if and only if
$\mathcal G_\alpha<\infty$.
\end{lemma}
\begin{proof}
Fix a side and suppress its subscript. Write
$\overline Q(y)=\sup_{\nu\in\cD}Q(\nu,y)$. For all sufficiently
large $y$, $\overline Q(y)\le\overline F(y/2)$, so that
$\sum_k A_k\overline Q(A_k)<\infty$ by \eqref{eq:first-tail}
and \eqref{eq:dyadic}. For $A=A_k$, $T=T_k$ and fixed $c>0$, put
\[
 g(t)=\Psi(A,t)/t,\qquad D_k(c)=\sum_{1\le n\le cT}g(n).
\]
The function $g$ is nonincreasing. For $cT\ge2$,
\[
 \int_1^{cT}g(t)\,dt\le D_k(c)\le g(1)+\int_1^{cT}g(t)\,dt,
 \qquad g(1)\log 2\le\int_1^2 g(t)\,dt .
\]
The last inequality uses monotonicity of $\Psi(A,t)$ in $t$.
Since the average of $g$ over $[1,L]$ decreases with $L$,
$D_k(c)\asymp\int_1^Tg(t)\,dt$ for large $k$, uniformly in $A$
with constants depending only on $c$.

In the height variable, $\Psi(y,n)/y$ is nonincreasing.
On $[A/2,A]$ we therefore have $\Psi(y,n)\ge\Psi(A,n)/2$,
and the full interval contributes if $\eps n^\alpha\le A/2$.
On $[A,2A]$ we have $\Psi(y,n)\le 2\Psi(A,n)$, and a contribution
requires $\eps n^\alpha\le2A$. Using these two partitions for the
lower and upper bounds, respectively, Tonelli's theorem gives
\[
 \frac14\sum_{k\ge1}A_kD_k((2\eps)^{-1/\alpha})
 \le\sum_{n\ge1}K(\eps n^\alpha,n)
 \le C_\eps+2\sum_{k\ge1}A_kD_k((2/\eps)^{1/\alpha}).
\]
Heights below $2$ enter only finitely many horizons. This proves
the equivalence on each side.
\end{proof}

Recall $\bar\delta=\max\{1,u-\ell\}$. For large $A$ and
$A/\bar\delta\le t\le A^{1/\alpha}$ every law has at least
$A/\bar\delta$ effective trials in \eqref{eq:profile}. Hence
\[
 \int_1^{A^{1/\alpha}}\Psi_\sigma(A,t)\,\frac{dt}{t}
 \ge \frac A{\bar\delta}\log(\bar\delta A^{1/\alpha-1})
       \sup_{\nu\in\cD}Q_\sigma(\nu,A).
\]
The logarithm is comparable to $\log A$ since $\alpha<1$.
For $A\ge\max\{|\ell|,|u|\}$ the two outward events at $A$
cover $\{\abs{X_1}>2A\}$. Summing and using \eqref{eq:dyadic} gives
\begin{equation}
\label{eq:second-from-criterion}
 \mathcal G_\alpha(\cD)<\infty
 \quad\Longrightarrow\quad
 \Ch\bigl(\abs{X_1}^2\log(1+\abs{X_1})\bigr)<\infty .
\end{equation}
In particular, the second moments of both side increments are
uniformly bounded.

\subsection{Truncation and accumulated deficits}

\begin{lemma}[One-sided estimate for feedback strategies]
\label{lem:upper}
Fix a side $\sigma$ and suppress the subscript in $Y_\sigma$,
$\delta_\sigma$, $Q_\sigma$ and $\Psi_\sigma$. Suppose
$\sup_{\nu\in\cD}\int Y^2\,d\nu\le V$ with $V\ge1$.
Let $M^\sigma_n=\max_{0\le j\le n}\sum_{i=1}^jY(X_i)$.
For every integer $r\ge2$ there exist $x_0=x_0(r,V,\bar\delta)$ and
a constant $C_r$ depending only on $r$ such that
for all $n\ge1$ and $x\ge x_0$,
\begin{equation}
\label{eq:upper-tail}
 \V(M^\sigma_n>x)\le C_r(nV/x^2)^r+
 C_r\sum_{j\ge0}\Psi(2^jx/(2r),n).
\end{equation}
\end{lemma}

\begin{proof}
Fix a strategy. Let $\nu_i$ be its conditional law at time $i$,
$\cF_i$ the natural filtration and $E_{i-1}$ conditional expectation
given $\cF_{i-1}$. Write $Y_i=Y(X_i)$, $\delta_i=\delta(\nu_i)$.
Take $x_0=64r\max\{2\bar\delta,\sqrt{2V}\}$ and $h=x/(64r)$.
Decompose
\[
 \eta_i=Y_i\one_{\{Y_i>h\}},\qquad e_i=E_{i-1}\eta_i,\qquad
 Y_i=\zeta_i+\eta_i-\delta_i-e_i .
\]
Then $\zeta_i$ is the centered truncation of $Y_i$ at $h$,
$E_{i-1}\zeta_i^2\le V$, and
$\zeta_i\le h+\bar\delta+V/h\le2h$.

\emph{Exceptional paths.}
For martingale differences $\xi_i\le y$, $y>0$, with
$E_{i-1}\xi_i^2\le V$, the argument of \citet{Bennett62} gives
\[
 E_{i-1}e^{\lambda\xi_i}\le e^{b(\lambda)},\qquad
 b(\lambda)=Vy^{-2}(e^{\lambda y}-1-\lambda y),\quad \lambda\ge0.
\]
Indeed $(e^{\lambda v}-1-\lambda v)/v^2$ extends to the nondecreasing
function $\lambda^2\int_0^1(1-s)e^{\lambda sv}\,ds$.
Stop the nonnegative supermartingale
$\exp\{\lambda\sum_{i\le j}\xi_i-jb(\lambda)\}$ at the first
crossing of $z>0$ or at $n$, whichever comes first. With
$\lambda=y^{-1}\log(1+zy/(nV))$ this yields
\[
 P\Bigl(\max_{j\le n}\sum_{i\le j}\xi_i>z\Bigr)
 \le e^{-\lambda z+nb(\lambda)}
 \le e^{z/y}(1+zy/(nV))^{-z/y}.
\]
For $\xi_i=\zeta_i$, $y=2h$ and $z=x/2$, the ratio $z/y$ is $16r$
and $zy=x^2/(64r)$. Thus for $nV/x^2\le1$ the bound is at most
$C_r(nV/x^2)^r$. Otherwise the trivial bound suffices.
Also $P(Y_i>h\mid\cF_{i-1})\le V/h^2$. Conditioning successively
from the last of any $r$ specified times gives
\[
 P\bigl(\#\{i\le n:Y_i>h\}\ge r\bigr)
 \le \binom nr(V/h^2)^r\le C_r(nV/x^2)^r .
\]

\emph{The jump needed for a crossing.}
Outside these two exceptional events, a crossing at $m$ forces
$\sum_{i\le m}\eta_i>x/2+D_m$, where $D_i=\sum_{l\le i}\delta_l$
and $D_0=0$. At most $r-1$ terms are positive, and $D_i$ is
nondecreasing. Some $i\le m$ must therefore satisfy
$Y_i>(x/2+D_{i-1})/r$.

\emph{Predictable deficit intervals.}
Let $I_{i,j}$ indicate that $D_{i-1}$ belongs to
$[(2^j-1)x,(2^{j+1}-1)x)$, $j\ge0$. For a qualifying draw in
this interval $Y_i>y_j=2^jx/(2r)$. Since $I_{i,j}$ is
$\cF_{i-1}$-measurable,
\[
 P(\exists i\le n:I_{i,j}=1,\ Y_i>y_j)
 \le E\sum_{i=1}^n I_{i,j} Q(\nu_i,y_j).
\]
On each path the visits to this interval are consecutive. The
total deficit incurred there is at most $2^jx+\bar\delta$,
allowing for the last draw to overshoot the right endpoint.
By \eqref{eq:profile}, $Q(\nu_i,y_j)\le
\Psi(y_j,n)(1/n+\delta_i/y_j)$. Consequently
\[
 \sum_{i=1}^n I_{i,j} Q(\nu_i,y_j)
 \le \Psi(y_j,n)\left(1+\frac{2^jx+\bar\delta}{y_j}\right)
 \le (2r+2)\Psi(y_j,n).
\]
Sum over $j$ and then take the supremum over strategies.
\end{proof}

Integrating \eqref{eq:upper-tail} over $x\ge a\ge x_0$ gives
\begin{equation}
\label{eq:upper-integral}
 \Ch((M^\sigma_n-a)_+)
 \le C_r(nV)^r a^{1-2r}
      +C_r\int_{a/(2r)}^\infty\Psi(y,n)\,dy .
\end{equation}
Indeed, the substitution $y=2^jx/(2r)$ in the $j$th integral
costs a factor $2r\,2^{-j}$ and gives a lower limit at least
$a/(2r)$. The factors sum to $4r$. For $a=a_n=\eps n^\alpha$
the first term divided by $n$ is of order
$n^{\alpha-1-r(2\alpha-1)}$. Choose $r$ so that
$r(2\alpha-1)>\alpha$. The remaining term divided by $n$ is
$C_r K_\sigma(a_n/(2r),n)$. By threshold invariance,
Lemma~\ref{prop:shape} and \eqref{eq:second-from-criterion},
$\cK_\eps<\infty$ supplies both the moment bound and summability.
Small $n$ contribute finitely by \eqref{eq:first-tail}. A union
bound for $M_n=\max(M_n^+,M_n^-)$ now proves sufficiency in all
entries marked $\cK_\eps$ in Table~\ref{tab:criteria}.

The proof also works when choices are confined to a prescribed
list of laws. Keep the original endpoints and restrict the supremum
in $\Psi$ to that list. In particular, for a single law $\nu$,
\eqref{eq:upper-integral} holds under $\nu^{\otimes n}$ with
$\Psi(y,n)$ replaced by $Q(\nu,y)\min\{n,y/\delta(\nu)\}$.

\section{Recovering many heights from one plan}
\label{sec:lower}

The test $\cK_\eps$ permits a different law at each height.
For each side and each sufficiently large horizon, we combine
selected heights in a single experiment. The same schedule works
for the maximum under independent products and, with one switch
after a target jump, for the terminal distance under feedback.
The finite-horizon lower bound involves only the retained groups.
We recover $\cK_\eps<\infty$ by summing over horizons with weight
$1/n$ and then regrouping by height.

\Needspace{10\baselineskip}
\begin{lemma}[A moment forced by terminal excesses]\label{lem:bootstrap}
In any finite dimension, for $1/2<\alpha\le1$, convergence of the
terminal $\mathbb E^*_{\mathrm{iid}}$ series at one positive
threshold implies $\Ch(\norm{X_1}^2)<\infty$.
\end{lemma}
\begin{proof}
The proof of Theorem~11.1 of the companion preprint uses the
same linear-jump argument.
Take $R\ge16\max\{1,\eps,\sup_\nu\int\norm{x}\,d\nu\}$.
Under $\nu^{\otimes n}$ consider the events
\[
 \{\norm{X_i}>Rn\}\cap\Bigl\{\sum_{j\ne i}\norm{X_j}\le Rn/4\Bigr\},
 \qquad 1\le i\le n .
\]
They are disjoint. The second condition is independent of the
first and has probability at least $3/4$ by Markov's inequality.
On each event, since $\sup_{\theta\in\Theta}\norm{\theta}\le R/16$
and $n^\alpha\le n$, the excess is at least
$Rn-Rn/4-Rn/16-Rn/16\ge Rn/2$.
Sum over $i$ and take the supremum over $\nu$ to obtain
\begin{equation}\label{eq:bootstrap}
 \mathbb E^*_{\mathrm{iid}}((\Delta_n-\eps n^\alpha)_+)
 \ge n^2\overline F(Rn).
\end{equation}
Thus $\sum_n n\overline F(Rn)<\infty$. Comparing consecutive
intervals $[Rn,R(n+1)]$ gives
$\Ch(\norm{X_1}^2)=2\int_0^\infty t\overline F(t)\,dt<\infty$.
\end{proof}

\subsection{Allocating trials to heights}\label{sec:schedule}

We first prove a finite-horizon inequality. Fix a side, omit
its subscript and assume, in addition to the model assumptions,
only that for some $V\ge1$,
\[
 \sup_{\nu\in\cD}\int Y^2\,d\nu\le V .
\]
Choose an endpoint-mean law $\nu_*$ with $\int Y\,d\nu_*=0$.
The endpoint is attained by compactness and continuity of the
mean. In the applications either series under consideration
dominates the terminal i.i.d.\ series in Lemma~\ref{lem:bootstrap}.
That lemma supplies the displayed bound, since $Y^2\le
2X^2+2\max\{|\ell|,|u|\}^2$. The finite-horizon argument below
does not require a second moment of the radial tail envelope.

\emph{Time and deficit budgets.}
For $a_n=\eps n^\alpha$ put
\[
 \tau=\min\{1,(4\eps)^{-1/\alpha}\},\qquad
 T_k'=\tau T_k,\qquad t_k(n)=\frac{n^2}{4T_k'} .
\]
At horizon $n$ retain the indices
\[
 \mathcal R_n=\{k\ge1:A_k\ge16\bar\delta,\ n\le T_k'\le n^2/64\}.
\]
The last two inequalities say that $n\le T_k'$ and $t_k(n)\ge16$.
Put $B=(n/\tau)^\alpha/4$, so $a_n\le B$ and $A_k\ge4B$
for every retained $k$. We require
\[
 4nV\le B^2,\qquad\text{equivalently}\qquad
 64V\tau^{2\alpha}n^{1-2\alpha}\le1 .
\]
This holds eventually because $2\alpha>1$. The retained set is
finite, and $T_{k+1}'/T_k'=2^{1/\alpha}>2$ gives
\[
 \sum_{k:\,T_k'\ge n}t_k(n)\le\frac{n}{4(1-2^{-1/\alpha})}<\frac n2.
\]
Thus the quadratic choice of $t_k(n)$ gives a geometric budget
across heights. Its dependence on $n$ will allow us to integrate
in time.

Fix $S\subseteq\mathcal R_n$. For each $k\in S$ choose a law
$\nu_{k,n}$ in the definition of $\Psi$ that achieves at least
half its supremum. In other words, putting
$z_k=\min\{t_k(n),A_k/\delta(\nu_{k,n})\}$, we have
$z_k Q(\nu_{k,n},A_k)\ge\Psi(A_k,t_k(n))/2$. A zero supremum
allows any choice. Set $m_k=\lfloor z_k/8\rfloor$.
The retention conditions give $z_k\ge16$, hence
\[
 \frac{z_k}{16}\le m_k\le\frac{t_k(n)}8,\qquad
 m_k\delta(\nu_{k,n})\le\frac{A_k}8,\qquad
 m_kQ(\nu_{k,n},A_k)\ge\frac{\Psi(A_k,t_k(n))}{32}.
\]
Run the groups in $S$ in increasing order of $k$, taking $m_k$
consecutive draws from $\nu_{k,n}$. Fill all unused positions with
$\nu_*$. The active length is at most $\sum_{k\in S}t_k(n)/8<n$.
Through the end of group $k$ the total deficit is bounded by
$\sum_{l\in S,\,l\le k} A_l/8\le A_k/4$, without any requirement
that the indices be consecutive. The set of product laws used at
individual draws is contained in
$\{\nu_*\}\cup\{\nu_{k,n}:k\in S\}$, of cardinality at most
$|S|+1$. Repeated laws count only once.

\emph{The first target.}
Under the independent plan denote the law at time $i$ by $\nu_i$.
A draw in group $k$ is a target if $Y_i>A_k$. Only group draws
are tested. Put $W_{i-1}=\sum_{l<i}(Y_l+\delta(\nu_l))$.
For a draw $i$ in group $k$ the probability of a previous target
or $W_{i-1}<-A_k/4$ is at most
\[
 \frac{nV}{(n/\tau)^{2\alpha}}+\frac{16nV}{A_k^2}
 \le 17V\tau^{2\alpha}n^{1-2\alpha}.
\]
Indeed, each earlier target has probability at most $V/(4B)^2$.
By independence, $W_{i-1}$ has mean zero and variance at most
$\sum_{l<i}E Y_l^2\le nV$. A union bound and Chebyshev's
inequality give the two terms above. Their sum is at most
$17/64<1/2$ by the choice of $n$.
Let $B_i$ be the event that $i$ is the first target and
$W_{i-1}\ge-A_k/4$. Independence of the current draw gives
$P(B_i)\ge Q(\nu_{k,n},A_k)/2$. By the deficit bound, on $B_i$,
\[
 U_i:=\sum_{l\le i}Y_l>A_k-A_k/4-A_k/4=A_k/2.
\]
In particular $(M_n-a_n)_+\ge A_k/4$ there.

For the terminal distance, follow the plan through the first
target and use $\nu_*$ thereafter, whether or not the centered
sum condition holds. This is a Borel rule since the switch uses
only finitely many tests of earlier observations. It assigns the
same probability to each $B_i$ as the independent plan. Indeed,
on prefixes with no earlier target the kernels agree through
time $i$. On $B_i$ all subsequent side increments have conditional
mean zero. Since $\Delta_n\ge U_n$, conditional Jensen gives
\[
 E[(\Delta_n-a_n)_+\mid\cF_i]\ge
 (E[U_n\mid\cF_i]-a_n)_+=(U_i-a_n)_+\ge A_k/4
 \quad\text{on }B_i .
\]
The $B_i$ are disjoint under each rule. Under the respective
plans, group $k$ contributes at least
$(A_k/4)(m_k/2)Q(\nu_{k,n},A_k)\ge A_k\Psi(A_k,t_k(n))/256$.
Thus, for every $S\subseteq\mathcal R_n$ and integer $m\ge |S|+1$,
\begin{equation}\label{eq:lower-schedule}
 \min\bigl\{\mathbb E^*((\Delta_n-a_n)_+),
        \mathbb E^*_{[m]}((M_n-a_n)_+)\bigr\}
 \ \ge\ \frac1{256}\sum_{k\in S}A_k\Psi(A_k,t_k(n)).
\end{equation}
For $S=\varnothing$ the right side is zero and the filler alone
suffices. Taking $S=\mathcal R_n$ and enlarging the product class
gives the unrestricted bound. The budget $m$ constrains only the
product maximum. The two sides of the mean interval may use
different plans, since each side bounds the same two-sided payoffs.

\subsection{Recovering the harmonic integral}

Choose $n_0$ so that $4nV\le B^2$ for $n\ge n_0$. Use
\eqref{eq:lower-schedule} with the full retained set and the
unrestricted product maximum. Summing with weight $1/n$ under
either convergence hypothesis and
applying Tonelli's theorem gives
\[
 \sum_{k\ge1}A_k\sum_{\substack{n\ge n_0\\ k\in\mathcal R_n}}
        \frac{\Psi(A_k,t_k(n))}{n}<\infty .
\]
For a fixed large $k$, the substitution $t=z^2/(4T_k')$ maps
$[8\sqrt{T_k'},T_k'/2]$ onto $[16,T_k'/16]$, with
$dt/t=2\,dz/z$. For $z$ in this interval we have
$n=\lceil z\rceil\ge\max\{2,n_0\}$, $n\le T_k'$ and
$t_k(n)\ge16$, hence $k\in\mathcal R_n$. Monotonicity in time
and $\int_{n-1}^n dz/z\le2/n$ give
\[
 \int_{16}^{T_k'/16}\Psi(A_k,t)\,\frac{dt}{t}
 \le4\sum_{\substack{n\ge n_0\\ k\in\mathcal R_n}}
                \frac{\Psi(A_k,t_k(n))}{n}.
\]
To reach $T_k$ put $c=16/\tau$ and again write
$\overline Q(y)=\sup_\nu Q(\nu,y)$. On $[1,16c]$ use
$\Psi(A_k,t)\le t\overline Q(A_k)$. Above $16c$ set $t=cs$ and
use $\Psi(A_k,cs)\le c\Psi(A_k,s)$. This gives
\[
 \int_1^{T_k}\Psi(A_k,t)\,\frac{dt}{t}
 \le 16c\,\overline Q(A_k)
    +c\int_{16}^{T_k'/16}\Psi(A_k,s)\,\frac{ds}{s}.
\]
The first term is summable after multiplication by $A_k$ by
\eqref{eq:first-tail} and \eqref{eq:dyadic}. Each omitted initial
$k$ has finite cost since $\Psi(A_k,t)\le t$. Applying the argument
on both sides proves $\mathcal G_\alpha<\infty$ and hence
$\cK_\eps<\infty$ by Lemma~\ref{prop:shape}. This proves necessity
for the independent product maximal upper expectation and for
all four feedback entries, each of which dominates the terminal
feedback upper expectation.

\section{Independent laws and the order of optimization}
\label{sec:independent}

Write $a_n=\eps n^\alpha$. In the necessity arguments below,
Lemma~\ref{lem:bootstrap} gives $\Ch(\abs{X_1}^2)<\infty$.
For sufficiency, even the weakest test $\mathcal J_\eps<\infty$
implies this bound. Indeed, with $C=1+\eps+u-\ell$ we have
$a_n+n\delta_\sigma(\nu)\le Cn$. Integrating over $[Cn,2Cn]$ gives
\[
 J_\sigma(a_n,n)\ge Cn\sup_{\nu\in\cD}Q_\sigma(\nu,2Cn).
\]
The sum of the two suprema dominates $\overline F(4Cn)$ for all
large $n$. Thus $\sum_n n\overline F(4Cn)<\infty$, as required.
Fix $V\ge1$ bounding the second moments of $X_1,Y_+(X_1),Y_-(X_1)$
uniformly over $\cD$. Work on one side, writing
$U_n^\sigma=\sum_{i=1}^nY_\sigma(X_i)$ and suppressing $\sigma$
where convenient.

\subsection{Terminal upper expectations}

\emph{A deterministic deficit.}
For an independent product with laws $\nu_1,\ldots,\nu_n$ put
$D=\sum_{i=1}^n\delta(\nu_i)$, $\bar x=x+D$.
Use the truncation in Lemma~\ref{lem:upper} with $h=\bar x/(64r)$.
For $x\ge a_n$ and large $n$, the probability that
$\sum_i\zeta_i>\bar x/2$ or at least $r$ draws have $Y_i>h$
is at most $C_r(nV/\bar x^2)^r$. On the remaining paths,
$U_n>x$ forces $\sum_i\eta_i>\bar x/2$ and hence some
$Y_i>\bar x/(2r)$. Consequently
\[
 P(U_n>x)\le C_r(nV/x^2)^r+
             nQ\bigl(\bar\nu,(x+D)/(2r)\bigr),
 \qquad \bar\nu=n^{-1}\sum_{i=1}^n\nu_i .
\]
Convexity gives $\bar\nu\in\cD$ with $\delta(\bar\nu)=D/n$.
To absorb the factor $2r$ in the shift, take
$\lambda=(2r)^{-1}\bar\nu+(1-(2r)^{-1})\nu_*$, where
$\delta(\nu_*)=0$. The law $\lambda$ is independent of $x$ and
$n\delta(\lambda)=D/(2r)$. Thus
\[
\begin{aligned}
 \int_{a_n}^\infty nQ\bigl(\bar\nu,(x+D)/(2r)\bigr)\,dx
 &\le (2r)^2n\int_{a_n/(2r)+n\delta(\lambda)}^\infty Q(\lambda,y)\,dy\\
 &\le (2r)^2nJ(a_n/(2r),n).
\end{aligned}
\]
Only after integration do we take the supremum over products.

\emph{One large draw under a fixed law.}
Take independent draws from $\nu$, with mean $m$ and side deficit
$\delta=\delta(\nu)$. At $x\ge a_n$ define
\[
 G_i(x)=\left\{\left(\sum_{j\ne i}(X_j-m)\right)^2+
                    \sum_{j\ne i}X_j^2<x^2\right\}.
\]
This event is independent of $X_i$. Its complement has probability
at most $2(n-1)V/x^2$ by Markov's inequality and independence,
hence at most $1/2$ for all large $n$, uniformly in $\nu,x,i$.
On $G_i(x)$ the sum of $Y_j$ over $j\ne i$ is at least
$-x-(n-1)\delta$. Also $|X_j|<x$ for $j\ne i$.
Since $x\ge\max\{|\ell|,|u|\}$ for large $n$, these other draws
all have $Y_j\le2x$. It follows that the events
$G_i(x)\cap\{Y_i>2x+n\delta\}$ are disjoint and imply $U_n>x$.
More precisely,
\[
\begin{aligned}
 P_{\nu^{\otimes n}}(U_n>x)&\ge\tfrac n2 Q(\nu,2x+n\delta),\\
 (U_n-x)_+&\ge
 \sum_{i=1}^n\one_{G_i(x)}(Y_i-2x-n\delta)_+ .
\end{aligned}
\]
In the second inequality at most one summand is positive.
Taking expectations at $x=a_n$ gives a lower bound
$(n/2)\int_{2a_n+n\delta}^\infty Q(\nu,y)\,dy$.
The supremum is again taken after integration.

Combining the bounds, for each fixed integer $r\ge2$ and all
sufficiently large $n$ we obtain
\begin{equation}\label{eq:terminalbounds}
\begin{aligned}
 \tfrac12 J_\sigma(2a_n,n)
 &\le n^{-1}\mathbb E^*_{\mathrm{iid}}((U_n^\sigma-a_n)_+)
 \le n^{-1}\mathbb E^*_{\mathrm{prod}}((U_n^\sigma-a_n)_+)\\
 &\le C_r V^r n^{r-1}a_n^{1-2r}+C_r J_\sigma(a_n/(2r),n).
\end{aligned}
\end{equation}
Since $\Delta_n=\max\{0,U_n^+,U_n^-\}$, its excess dominates
each side's excess and is bounded by their sum. Taking
$r(2\alpha-1)>\alpha$ makes the remainder summable.
Threshold invariance now proves both $\mathcal J_\eps$ entries.

\subsection{Choquet integrals for independent laws}

For necessity it suffices to consider the terminal i.i.d.\
Choquet series. At each $x\ge a_n$ and for each $\nu\in\cD$ take
\[
 v=\min\{1,4x/(n\delta(\nu))\},\qquad
 \lambda=(v/4)\nu+(1-v/4)\nu_* .
\]
Here $v=1$ for zero deficit. Then $n\delta(\lambda)\le x$, and
the probability bound just proved under $\lambda^{\otimes n}$ gives
\[
 \V_{\mathrm{iid}}(\Delta_n>x)
 \ge \tfrac n2 Q(\lambda,2x+n\delta(\lambda))
 \ge \tfrac{nv}{8}Q(\nu,4x).
\]
Taking the supremum over $\nu$ at this height yields
$\V_{\mathrm{iid}}(\Delta_n>x)\ge\Psi(4x,n)/8$.
No measurable selection in $x$ is needed, since the comparison
is pointwise between measurable functions. Integrating gives
\[
 C_{\V_{\mathrm{iid}}}((\Delta_n-a_n)_+)
 \ge \frac1{32}\int_{4a_n}^\infty\Psi(y,n)\,dy
 =\frac n{32} K(4a_n,n).
\]
Summing for each side forces $\cK_{4\eps}<\infty$. The three other
independent Choquet series dominate this one. Sufficiency follows
from Section~\ref{sec:upper}.

\subsection{One i.i.d.\ law for the running maximum}\label{sec:iidmax}

\begin{proposition}\label{prop:iidmax}
For $1/2<\alpha<1$, the maximal $\mathbb E^*_{\mathrm{iid}}$
series converges at $\eps$ if and only if $\mathcal H_\eps<\infty$.
\end{proposition}
\begin{proof}
The moment bound at the start of this section applies in either
direction by \eqref{eq:order}. For one side and one law $\nu$ put
$\delta=\delta_\sigma(\nu)$, $Q(y)=Q_\sigma(\nu,y)$ and
\[
 B_\nu(a,n)=\int_a^\infty Q(y)\min\{n,y/\delta\}\,dy .
\]
By the fixed-law version of \eqref{eq:upper-integral}, uniformly
in $\nu$ for all large $n$,
\[
 E_{\nu^{\otimes n}}(M_n^\sigma-a_n)_+
 \le C_r(nV)^r a_n^{1-2r}+C_r B_\nu(a_n/(2r),n).
\]
Taking the supremum over $\nu$ replaces $B_\nu$ by $nH_\sigma$.
Use both sides, $r(2\alpha-1)>\alpha$ and threshold invariance
to conclude sufficiency.

For necessity, keep $\nu$ fixed throughout the height integral.
At $x\ge a_n$ use only the first
$m=\min\{n,\lfloor x/\delta\rfloor\}$ draws, with $m=n$ if
$\delta=0$. For $a_n\ge2\bar\delta$ we have
$m\ge\min\{n,x/\delta\}/2$. At $i\le m$ require $Y_i>4x$,
no earlier such draw and $\sum_{l<i}(Y_l+\delta)\ge-x$.
By a union bound and Chebyshev's inequality the two conditions
on the past hold with probability at least
$1-nV/(16x^2)-nV/x^2\ge1/2$ for all large $n$. They are
independent of $Y_i$. Since $(i-1)\delta\le x$, the side sum
at the target exceeds $4x-x-x>x$. Disjointness gives
\[
 P_{\nu^{\otimes n}}(M_n^\sigma>x)
 \ge \tfrac14 Q(4x)\min\{n,x/\delta\}.
\]
Integrating with $y=4x$ and using
$\min\{n,y/(4\delta)\}\ge\min\{n,y/\delta\}/4$ yields
$E_{\nu^{\otimes n}}(M_n^\sigma-a_n)_+\ge B_\nu(4a_n,n)/64$.
Only the length of the prefix varied with $x$. Taking the
supremum over $\nu$ now and summing with weight $1/n$ proves
$\mathcal H_{4\eps}<\infty$.
\end{proof}

This completes the classification in Table~\ref{tab:criteria}.
Section~\ref{sec:examples} proves the strictness assertions.

\section{Two logarithmic bounds and moment conditions}
\label{sec:reform}

\subsection{Proof of Theorem~\ref{thm:transfer}}\label{sec:logproof}

\emph{Sufficiency.}
Suppose $w_n\ge c\log(en)$ eventually for some $c>0$ and the premise
of \eqref{eq:transfer} holds at $\eps>0$. The series with $w_n=1$
then converges, so Lemma~\ref{lem:bootstrap} gives a finite radial
second Choquet moment. By \eqref{eq:terminalbounds}, on each side,
\[
 \sum_n\log(en)J_\sigma(2a_n,n)<\infty,\qquad a_n=\eps n^\alpha .
\]
Fix a side and suppress its index. Each doubling interval above
$4a_n$ can be estimated by the same terminal test. Indeed, for
$A\ge4a_n$ mix $\nu$ with an endpoint-mean law, assigning weight
$v=\min\{1,A/(4n\delta(\nu))\}$ to $\nu$. The shifted threshold
$2a_n+nv\delta(\nu)$ is at most $3A/4$, and $nv\ge
\min\{n,A/\delta(\nu)\}/4$. Integrating the mixture tail over
$[3A/4,A]$ gives
\[
 J(2a_n,n)\ge \frac{Av}{4}Q(\nu,A).
\]
Taking the supremum over $\nu$ yields $J(2a_n,n)\ge
A\Psi(A,n)/(16n)$. Since $\Psi(y,n)\le 2\Psi(A,n)$ for
$A\le y\le2A$, the contribution of this interval to $K(4a_n,n)$
is at most $32J(2a_n,n)$.

At most $C_\eps\log(en)$ such intervals cover $[4a_n,n]$ when
it is nonempty. For $y\ge n$ use $\Psi(y,n)/n\le
\overline Q(y)=\sup_\nu Q(\nu,y)$. Tonelli's theorem gives
\[
 \sum_{n\ge1}\int_n^\infty\overline Q(y)\,dy
 =\int_0^\infty\lfloor y\rfloor\overline Q(y)\,dy<\infty,
\]
since $\overline Q(y)\le\overline F(y/2)$ for large $y$.
Adding the two sides gives $\cK_{4\eps}<\infty$.
The classification in Theorem~\ref{thm:scalar} gives the conclusion
at every positive threshold. This direction only used the eventual
lower bound on $w_n$.

\emph{Sharpness.}
Suppose $\liminf w_n/\log n=0$. Choose integers $N_l\uparrow\infty$
so that, with $k_l=\lfloor(\alpha/3)\log_2 N_l\rfloor$,
\begin{equation}\label{eq:block-choice}
 k_1\ge2,\qquad k_{l+1}>2k_l,\qquad w_{N_l}\le 2^{-l} k_l .
\end{equation}
There are arbitrarily large choices at each stage since
$k_l/\log N_l$ tends to a positive constant. In block $l$ place
mass $c\,k_l^{-2}2^{-2j}$ at $-2^j$ for $k_l\le j\le2k_l$.
Let $P$ and $B$ be the total mass and absolute first moment of
these atoms. Both are $O(c)$, so for small $c>0$ we can place
mass $1/2+B$ at one and $1/2-P-B$ at zero. The resulting law
$\nu$ has mean $1/2$. The family
$\cD=\operatorname{conv}\{\delta_0,\delta_1,\nu\}$ is weakly
compact with mean interval $[0,1]$. Above height one its radial
envelope is the left tail of $\nu$. For the negative atoms the second
moment and the quadratic-logarithmic moment are respectively
\[
 c\sum_l \frac{k_l+1}{k_l^2}<\infty,\qquad
 c\sum_l k_l^{-2}\sum_{j=k_l}^{2k_l}\log(1+2^j)=\infty.
\]
Each block contributes at least $c\log 2$ to the latter.
Thus \eqref{eq:first-tail}
holds, but \eqref{eq:second-from-criterion}, Lemma~\ref{prop:shape}
and the classification in Theorem~\ref{thm:scalar} give divergence
of the feedback terminal series at every positive threshold.

It remains to show that even the weighted product series converges.
Only the left tail contributes. A mixture having weight $v$ on
$\nu$ has deficit at least $v/2$. The contribution of block $l$,
with $k=k_l$, to its shifted tail integral at $a=\eta n^\alpha$
is at most
\begin{align*}
 \frac{cv}{k^2}\sum_{j=k}^{2k}2^{-2j}(2^j-a-nv/2)_+
 &\le \frac{C v}{k^2(a+nv/2)}\one_{\{a<2^{2k}\}}\\
 &\le \frac{2C}{k^2 n}\one_{\{a<2^{2k}\}} .
\end{align*}
The first bound sums $2^{-j}$ over $2^j>a+nv/2$. The second
is uniform in $v$, so we can sum these bounds over the blocks
before taking the supremum. Fix $\eta>0$. Since $N_l^\alpha\ge
2^{3k_l}$, for all large $l$ the indicator forces $n\le N_l$.
By monotonicity of $w_n$ and \eqref{eq:block-choice}, the weighted
sum for each such block is bounded by
\[
 \frac{2C}{k_l^2}\sum_{n\le N_l}\frac{w_n}{n}
 \le \frac{2Cw_{N_l}}{k_l^2}(1+\log N_l)\le C_\alpha 2^{-l}.
\]
Each earlier block affects only finitely many horizons. Hence
$\sum_n w_nJ_-(\eta n^\alpha,n)<\infty$ for every $\eta>0$.
In \eqref{eq:terminalbounds} take an integer $r\ge2$ with
$r(2\alpha-1)>\alpha+b$. The weighted remainder is
$O(n^{b+\alpha-1-r(2\alpha-1)})$, which is summable. Applying
the product bound with $\eta=\eps/(2r)$ proves the claimed
failure of \eqref{eq:transfer} for this one family at all positive
thresholds. \hfill$\square$

\subsection{Proof of Theorem~\ref{thm:number}}\label{sec:numproof}

\emph{Sufficiency of logarithmically many laws.}
The right side of \eqref{eq:number} implies the left side by
Theorem~\ref{thm:scalar} and inclusion. Conversely, assume the
left side and suppose $m_n\ge c\log n$ eventually for some $c>0$.
A product repeating one law is admissible since $m_n\ge1$, and
its maximum dominates its terminal distance. Lemma~\ref{lem:bootstrap}
therefore gives the moment bound needed in Section~\ref{sec:schedule}.
Fix a side. If $g_n=|\mathcal R_n|>0$, comparison of the first and
last retained times gives
$2^{(g_n-1)/\alpha}\le(n^2/64)/n$. Hence $g_n\le C_\alpha\log(en)$,
also when $g_n=0$. Eventually $m_n-1\ge(c/2)\log n$, so one can
fix an integer $D\ge1$ with $g_n\le D(m_n-1)$ for all large $n$.

Partition $\mathcal R_n$ in increasing order into $D$ lists
$S_1,\ldots,S_D$ of size at most $m_n-1$, allowing empty lists.
In each list the extra slot is reserved for $\nu_*$. Apply
\eqref{eq:lower-schedule} separately with $S=S_j$ and $m=m_n$.
The products may differ, but their expectations are bounded by
the same supremum. Adding the $D$ inequalities gives
\[
 \sum_{\text{retained }k} A_k\Psi(A_k,t_k(n))
 \le 256D\,\mathbb E^*_{[m_n]}((M_n-\eps n^\alpha)_+).
\]
Harmonic summation as in Section~\ref{sec:lower}, first for this
side and then for the other, gives $\cK_\eps<\infty$.

\emph{An upper bound with a prescribed number of laws.}
Assume a uniform second-moment bound $V$ as in
Lemma~\ref{lem:upper}. Fix a list $F\subset\cD$ with $1\le
\#F\le m$. Keep the endpoints of the original mean interval.
The proof of \eqref{eq:upper-integral} for a product drawn from
this list uses only the profile $\Psi_{\sigma,F}$ obtained by
restricting \eqref{eq:profile} to $F$. Bounding a finite maximum
by a sum gives, for every $b>0$,
\[
 \int_b^\infty\Psi_{\sigma,F}(y,n)\,dy
 \le\sum_{\nu\in F}\int_b^\infty
       Q_\sigma(\nu,y)\min\{n,y/\delta_\sigma(\nu)\}\,dy
 \le mnH_\sigma(b,n).
\]
Now take the supremum over products and lists. For all large $a$,
uniformly in $m$,
\begin{equation}\label{eq:few}
 \frac1n\mathbb E^*_{[m]}((M_n^\sigma-a)_+)
 \le C_r V^r n^{r-1}a^{1-2r}+C_r m H_\sigma(a/(2r),n).
\end{equation}
If $(m_n)$ is bounded and $\mathcal H_\eps<\infty$, the required
moment bound follows from $\mathcal J_\eps\le\mathcal H_\eps$
and Section~\ref{sec:independent}. Sum \eqref{eq:few} over both
sides and all horizons with $a=\eps n^\alpha$ and
$r(2\alpha-1)>\alpha$. Threshold invariance gives sufficiency,
and necessity follows from $m_n\ge1$ and
Proposition~\ref{prop:iidmax}.

\emph{Sharpness.}
If the lower limit is zero, choose $N_l,k_l$ as in
\eqref{eq:block-choice} with $m_n$ in place of $w_n$.
Fix $0<s<1/\alpha-1$. For $k_l\le j\le2k_l$, put $A_j=2^j$ and set
\[
 d_j=A_j^{-s},\qquad q_j=k_l^{-2}A_j^{-(2+s)},\qquad
 \nu_j=q_j\delta_{-2A_j}+(1-q_j)\delta_{(d_j+2A_jq_j)/(1-q_j)}.
\]
The mean of $\nu_j$ is $d_j$. As $d_j+2A_jq_j\to0$, we may choose
$k_1$ so large that all the positive atoms lie in $(0,1)$.
Form the family of all probability mixtures of these laws and
$\delta_0,\delta_1$. The generators form a compact set since
$\nu_j\to\delta_0$ weakly. The mixture map from probability
measures on that compact set is weakly continuous. Thus the family
is convex and weakly compact, and $\Theta=[0,1]$.
For $y\ge1$ the radial envelope is at most
$\sum_jq_j\one_{\{y<2A_j\}}$, with $j$ restricted to these
blocks. Thus the radial second Choquet moment is bounded by
$1+4\sum_j A_j^2q_j<\infty$.

At height $A_j$ the law $\nu_j$ alone contributes
$q_j\min\{t,A_j^{1+s}\}$ to the left profile. Integrating on
$[A_j^{1+s},T_j]$ bounds the $j$th term of \eqref{eq:criterion}
from below by
\[
 A_jq_j A_j^{1+s}\log\frac{T_j}{A_j^{1+s}}
 = (1/\alpha-1-s)(\log 2)\,\frac{j}{k_l^2}.
\]
Each block contributes at least a fixed positive constant, so
$\mathcal G_\alpha=\infty$ and $\cK_\eps=\infty$ for all $\eps>0$.

For a fixed mixture $\mu$ with weights $v_j$ on
$\nu_j$, the left deficit $\delta$ satisfies $\delta\ge
\sum_j v_jd_j$. For $\delta>0$,
\begin{align*}
 \int_a^\infty Q_-(\mu,y)\min\{n,y/\delta\}\,dy
 &\le\frac{1}{\delta}\sum_{2A_j>a} v_j q_j \int_a^{2A_j}y\,dy\\
 &\le 2\sum_l \frac{\one_{\{a<2^{2k_l+1}\}}}{k_l^2}
          \frac{\sum_{j=k_l}^{2k_l} v_jd_j}{\delta}.
\end{align*}
Here $A_j^2q_j=k_l^{-2}d_j$ within block $l$. For each block the ratio
$\sum_{j=k_l}^{2k_l}v_jd_j/\delta$ is at most one. The zero-deficit law has zero
left tail, and all right tails vanish. Taking the supremum and
dividing by $n$ gives
\[
 H_-(a,n)\le\frac{2}{n}\sum_l k_l^{-2}
                         \one_{\{a<2^{2k_l+1}\}} .
\]
Fix $\eta>0$ and put $a=\eta n^\alpha$. For all large $l$ the
indicator forces $n\le N_l$. By monotonicity of $m_n$, the
contribution of this block to $\sum_n m_nH_-(\eta n^\alpha,n)$
is at most $2k_l^{-2}m_{N_l}(1+\log N_l)\le C_\alpha 2^{-l}$.
The earlier blocks again affect finitely many horizons. Thus this
series converges for every $\eta>0$. Apply \eqref{eq:few} with
$r(2\alpha-1)>\alpha$ and $\eta=\eps/(2r)$ to obtain the left
side of \eqref{eq:number} at every positive threshold.
\hfill$\square$

\subsection{Moment conditions}

Let $\overline Q_\sigma(a)=\sup_\nu Q_\sigma(\nu,a)$.
For $a\ge 2\max\{|\ell|,|u|\}$ we have
\begin{equation}\label{eq:outward-radial}
 \overline Q_\sigma(a)\le\overline F(a/2).
\end{equation}

\begin{corollary}[Moment bounds]
\label{cor:moments}
Let $p=1+1/\alpha$.
\begin{enumerate}
\item $\Ch(\abs{X_1}^p)<\infty\Rightarrow\mathcal G_\alpha(\cD)<\infty
\Rightarrow\Ch(\abs{X_1}^2\log(1+\abs{X_1}))<\infty$.
\item If $\Theta$ is a single point, each of the three tests is finite
if and only if $\Ch(\abs{X_1}^p)<\infty$.
\item Suppose that there are $C_0,a_0>0$ such that
\begin{equation}
\label{eq:tail-deficit}
 Q_\sigma(\nu,a)\le C_0\,\delta_\sigma(\nu)\,\overline Q_\sigma(a)
 \qquad(\nu\in\cD,\ a\ge a_0,\ \sigma\in\{+,-\}).
\end{equation}
Then $\mathcal G_\alpha(\cD)<\infty$ if and only if
$\Ch(\abs{X_1}^2\log(1+\abs{X_1}))<\infty$.
\end{enumerate}
Neither implication in part~1 can be reversed in general.
\end{corollary}

Condition \eqref{eq:tail-deficit} holds with $C_0=1/d_0$ if
$\cD$ is a finite convex hull and, on each side, each generator
either has no outward tail above $a_0$ or has deficit at least
$d_0>0$. Indeed, the total weight of the latter generators is at
most the mixture deficit divided by $d_0$.

\begin{proof}
For part~1, if $A_k\ge2\max\{\abs\ell,\abs u\}$, then
$\Psi_\sigma(A_k,t)\le t\overline F(A_k/2)$ by
\eqref{eq:outward-radial}, so the $k$th term of
\eqref{eq:criterion} is at most
$2A_kT_k\overline F(A_k/2)=2\cdot2^{kp}\overline F(2^{k-1})$. Summation
and \eqref{eq:dyadic} with $f(t)=t^p$ and $\gamma=1/2$ give the first
implication. The second is \eqref{eq:second-from-criterion}.

For part~2, all deficits vanish. Integrating from $a$ to $2a$ gives
$J_\sigma(a,n)\ge a\overline Q_\sigma(2a)$. For each large
$A=A_k$ there are at least $c_\eps A^{1/\alpha}$ integers $n$ with
$A\le\eps n^\alpha<2A$. Their contribution to $\mathcal J_\eps$ is
at least
\[
 c_\eps A^p\bigl(\overline Q_+(4A)+\overline Q_-(4A)\bigr)
 \ge c_\eps A^p\overline F(8A).
\]
These sets of integers are disjoint over $k$. Now use
\eqref{eq:dyadic}, part~1, Lemma~\ref{prop:shape} and \eqref{eq:order}.

For part~3, laws with zero deficit have no outward tail above
$a_0$, and for the other laws
$Q_\sigma(\nu,a)\min\{t,a/\delta_\sigma(\nu)\}\le C_0a\overline Q_\sigma(a)$.
Hence $\Psi_\sigma(a,t)\le C_0a\overline Q_\sigma(a)$ for $a\ge a_0$, and
for large $k$ the contribution of side $\sigma$ at $k$ in \eqref{eq:criterion} is at most
\[
 C_0A_k^2\overline Q_\sigma(A_k)\log T_k
 \le\frac{C_0\log 2}{\alpha}\,k\,2^{2k}\,\overline F(2^{k-1}),
\]
by \eqref{eq:outward-radial}. Since $f(t)=t^2\log(1+t)$ satisfies
$f(2^k)\ge(\log2)k2^{2k}$, \eqref{eq:dyadic} with $\gamma=1/2$ shows
that $\Ch(f(\abs{X_1}))<\infty$ implies $\mathcal G_\alpha(\cD)<\infty$.
The converse is part~1.

To see sharpness, Example~\ref{ex:three} with $\beta>2$ satisfies
\eqref{eq:tail-deficit} and has finite quadratic-logarithmic moment.
Its $p$th moment is infinite since $p>2$. In the other direction,
a single centered symmetric law with tail of order $y^{-q}$,
$2<q<p$, has finite quadratic-logarithmic moment and infinite
$p$th moment. Part~2 then gives $\mathcal G_\alpha=\infty$.
\end{proof}

\subsection{Checking a finite list of laws}\label{sec:finite}

When the family is specified by a finite list of distributions and
their mixtures, one can check all twelve entries without optimizing
over the whole convex hull. The terminal test requires an extra
one-dimensional optimization for each generator on each side.

\begin{proposition}[Finitely many generators]\label{prop:finite}
Suppose $\cD=\operatorname{conv}\{\nu_1,\ldots,\nu_m\}$. Fix a
side $\sigma$, put $Z=(Y_\sigma)_+$, $\delta_i=\delta_\sigma(\nu_i)$
and define
\begin{equation}\label{eq:finite-terminal}
 I_i(x)=\int (Z-x)_+\,d\nu_i,\qquad
 R_i(a,n)=\sup_{0\le v\le1}v I_i(a+nv\delta_i).
\end{equation}
Then
\begin{equation}\label{eq:finite-sandwich}
 \max_{i\le m}R_i(a,n)\le J_\sigma(a,n)
 \le\sum_{i=1}^m R_i(a,n),\qquad K_\sigma(a,n)\le mH_\sigma(a,n).
\end{equation}
Thus $\mathcal J_\eps<\infty$ if and only if
$\sum_nR_i(\eps n^\alpha,n)<\infty$ for each generator on each
side. The tests $\cK_\eps$ and $\mathcal H_\eps$ are finite if
and only if every generator on each side satisfies
\[
 \int Z^{1+1/\alpha}\,d\nu_i<\infty
 \quad\text{if }\delta_\sigma(\nu_i)=0,\qquad
 \int Z^2\log(1+Z)\,d\nu_i<\infty
 \quad\text{if }\delta_\sigma(\nu_i)>0 .
\]
\end{proposition}
\begin{proof}
For the lower bound on $J_\sigma$, mix $\nu_i$ with a law of
zero deficit on this side, assigning weight $v$ to $\nu_i$.
The deficit of the mixture is $v\delta_i$, and its integrated
tail above the shifted level is at least $v I_i(a+nv\delta_i)$.
For the upper bound, let $v_i$ be the weights of any mixture and
write $\delta=\sum_i v_i\delta_i$. Since $\delta\ge v_i\delta_i$
and each $I_i$ is nonincreasing,
\[
 \sum_i v_i I_i(a+n\delta)
 \le \sum_i v_i I_i(a+nv_i\delta_i)\le\sum_i R_i(a,n).
\]
For $v_i>0$ we also have
$v_i\min\{t,y/\delta\}\le\min\{t,y/\delta_i\}$, including
$\delta_i=0$. Put $P_i(y,t)=Q_\sigma(\nu_i,y)\min\{t,y/\delta_i\}$.
Then
\[
 \max_i P_i(y,t)\le\Psi_\sigma(y,t)\le\sum_i P_i(y,t).
\]
After integration over $y\ge a$ at $t=n$ and division by $n$, each term
on the right is at most $H_\sigma(a,n)$. This proves
\eqref{eq:finite-sandwich}.

By Lemma~\ref{prop:shape}, the last display also reduces
finiteness of $\cK_\eps$ to finiteness of \eqref{eq:criterion}
with each individual $P_i$ in place of $\Psi_\sigma$ on its
side. For large $A=A_k$, the corresponding term is
\[
 A Q_\sigma(\nu_i,A)\int_1^{A^{1/\alpha}}
        \min\{t,A/\delta_i\}\frac{dt}t
 \asymp Q_\sigma(\nu_i,A)
 \begin{cases}
 A^{1+1/\alpha},&\delta_i=0,\\
 A^2\log A,&\delta_i>0,
 \end{cases}
\]
by Section~\ref{sec:heuristics}. The constants may depend on
the generator. Apply \eqref{eq:dyadic} to its strict outward tail,
then use $H_\sigma\le K_\sigma\le mH_\sigma$.
\end{proof}

Both bounds on $J_\sigma$ in \eqref{eq:finite-sandwich} can be
strict. Take $\nu_1=(\delta_{-4}+4\delta_1)/5$ and
$\nu_2=(2\delta_{-5}+3\delta_5)/5$, with means zero and one.
On the left at $a=1$, $n=2$, we have $R_1=3/5$ and $R_2=4/5$.
A mixture with weight $v$ on $\nu_2$ has shifted level $1+2v$,
so
\[
 J_-(1,2)=\max_{0\le v\le1}
 \frac{(1-v)(3-2v)+2v(4-2v)}5
 =\frac{33}{40}
\]
at $v=3/4$. Checking the generators separately decides
summability even when the optimal mixture uses both tails.

For a positive deficit, \eqref{eq:finite-terminal} amounts to
maximizing $z I_i(a+z)$ on $[0,n\delta_i]$ and dividing by
$n\delta_i$. In many examples the following moment test eliminates
even this optimization.

\begin{corollary}\label{cor:finite-tail}
In Proposition~\ref{prop:finite}, suppose that, for each generator
and side with $\delta_i>0$, there are a nonnegative eventually
nonincreasing function $L_i$ and constants $c_i,C_i>0$ such that
\[
 c_i L_i(y)\le y^2 Q_\sigma(\nu_i,y)\le C_i L_i(y)
 \qquad\text{for all sufficiently large }y.
\]
The functions and constants may depend on the side. Then
$\mathcal J_\eps<\infty$ if and only if each zero-deficit side has
finite outward moment of order $1+1/\alpha$ and each positive-deficit
side has finite outward second moment.
\end{corollary}
\begin{proof}
For $\delta_i=0$, $R_i(a,n)=I_i(a)$. At $a_n=\eps n^\alpha$,
Tonelli's theorem gives
\[
 \sum_n I_i(a_n)
 =\int_0^\infty Q_\sigma(\nu_i,y)
            \lfloor (y/\eps)^{1/\alpha}\rfloor\,dy .
\]
The counting factor is comparable to $y^{1/\alpha}$ at infinity,
giving the stated power moment.

For $\delta_i>0$, taking $v=1$ and using $a_n\le\eps n$ gives
\[
 \sum_n R_i(a_n,n)\ \ge\
 \sum_n I_i((\eps+\delta_i)n)
 =\int_0^\infty Q_\sigma(\nu_i,y)
           \left\lfloor\frac{y}{\eps+\delta_i}\right\rfloor dy .
\]
Thus the second moment is necessary without any tail-shape
assumption. For sufficiency, the lower bound on $y^2Q_\sigma$
and the finite second moment yield
$\int_{y_0}^\infty L_i(y)\,dy/y<\infty$ for some $y_0>0$.
By the upper bound and monotonicity, for large $a$ and $z\ge0$,
\[
 I_i(a+z)\le C_i L_i(a)\int_{a+z}^\infty y^{-2}\,dy
 =\frac{C_i L_i(a)}{a+z}.
\]
Consequently $R_i(a_n,n)\le C_iL_i(a_n)/(n\delta_i)$. The latter
bound is summable by integral comparison, since for large $N$
\[
 \int_N^\infty L_i(\eps t^\alpha)\,\frac{dt}{t}
 =\frac1\alpha\int_{\eps N^\alpha}^\infty L_i(y)\,\frac{dy}{y}.
\]
Now apply \eqref{eq:finite-sandwich} on both sides.
\end{proof}

Only eventual monotonicity up to constant factors is needed here.
The sparse example in Section~\ref{sec:sparse} explains why the
second moment alone does not suffice in general.

\section{Examples}
\label{sec:examples}

\subsection{Terminal and maximal shortfalls}

\begin{example}
\label{ex:three}
Fix $1/2<\alpha<1$ and $\beta\in\R$. Let $\nu$ be a law supported in
$(-\infty,1]$ with mean $1/2$ and left tail
$q(y)=\nu(x<-y)$ satisfying
\begin{equation}
\label{eq:three-tail}
 c\,y^{-2}(\log y)^{-\beta}\le q(y)\le C\,y^{-2}(\log y)^{-\beta}
 \qquad(y\ge \bar y)
\end{equation}
for some constants $0<c\le C$ and $\bar y>1$. Such a law exists
by mixing $\delta_1$ with the law of $-W$, where $W>0$ has a tail
of this order. Choose the weights to give mean $1/2$. Let
$\cD=\operatorname{conv}\{\delta_0,\delta_1,\nu\}$. This family is
convex and weakly compact, being the image of a simplex under a
continuous map. It satisfies \eqref{eq:first-tail} and
$\Theta=[0,1]$. The tests have the following thresholds.
\begin{enumerate}
\item $\cK_\eps$ and $\mathcal H_\eps$ are finite if and only if
$\beta>2$, equivalently $\Ch(\abs{X_1}^2\log(1+\abs{X_1}))<\infty$.
\item $\mathcal J_\eps$ is finite if and only if $\beta>1$,
equivalently $\int(x^-)^2\,\nu(dx)<\infty$.
\end{enumerate}
In both parts the thresholds do not depend on $\eps>0$.
\end{example}

The condition $\int(x^-)^2\,d\nu<\infty$ in part~2 is the moment
condition of Kiefer and Wolfowitz for the walk $-S_n$, which under
$\nu^{\otimes n}$ has negative drift $-1/2$
(see \citet[Theorems 5 and 6 with $k=1$]{KieferWolfowitz56}
and \citet{ChowLai75}). The proof below shows that $\nu$ alone
attains the terminal tail test up to a constant factor.

\begin{proof}
A mixture $\mu=w_0\delta_0+w_1\delta_1+w\nu$ has no right
outward tail. On the left,
\[
 Q_-(\mu,a)=wq(a),\qquad \delta_-(\mu)=w_1+w/2\ge w/2\qquad(a\ge0).
\]
It follows that $\Psi_-(a,t)=q(a)\min\{t,2a\}$, attained by
$\nu$ for all $a,t$, so $H_-=K_-$ pointwise. For all large $k$,
\[
 \int_1^{T_k}\min\{t,2A_k\}\,\frac{dt}t
 =2A_k-1+2A_k\log\frac{T_k}{2A_k}.
\]
Thus the $k$th term of \eqref{eq:criterion} is of order
$kA_k^2q(A_k)\asymp k^{1-\beta}$. This gives the first threshold
and agrees with Proposition~\ref{prop:finite}.

For $\beta>0$, Corollary~\ref{cor:finite-tail} applies with
$L(y)=(\log y)^{-\beta}$ on the unbounded side. For every
$\beta$, the exact order of the terminal test can also be read off
from \eqref{eq:finite-terminal}. Write $I(z)=\int_z^\infty q(y)\,dy$.
The two point masses have no outward tails, so the two bounds in
\eqref{eq:finite-sandwich} coincide and give
\[
 J_-(a,n)=\sup_{0<w\le1}wI(a+nw/2).
\]
Integration over $[z,2z]$ gives a lower bound of order
$z^{-1}(\log z)^{-\beta}$. On $[2^h z,2^{h+1} z]$, $h\ge0$,
the integral is bounded above by
$C2^{-h}(1+h)^{|\beta|}z^{-1}(\log z)^{-\beta}$ for large $z$.
Thus $I(z)\asymp z^{-1}(\log z)^{-\beta}$ at
infinity. With $a=\eps n^\alpha$ we have
$\log(a+nw/2)\asymp\log n$ uniformly in $0<w\le1$ and
$w/(a+nw/2)\le2/n$. Taking $w=1$ gives the matching lower bound.
Consequently
\[
 J_-(\eps n^\alpha,n)\asymp\frac{1}{n(\log n)^\beta}.
\]
This series and $2\int_0^\infty yq(y)\,dy$ are finite exactly when
$\beta>1$.
\end{proof}

To interpret the gap, write $X_i=1-C_i$ for unit premium and
claim $C_i\ge0$. Then $\Delta_j=(\sum_{i\le j} C_i-j)_+$.
For $1<\beta\le2$, the terminal shortfall has summable expected
excesses with harmonic weights under independent sampling. With
feedback, switching to unit claims after a large loss preserves
the deficit. The schedule in Section~\ref{sec:schedule} exploits
this option for the terminal payoff. For the maximum the same loss
is already recorded when it occurs.

\Needspace{13\baselineskip}
\subsection{Identical outward tails and different maximal criteria}
\label{sec:matched}

\begin{example}\label{ex:pair}
Fix $0<\kappa<1/\alpha-1$ and $\beta\in\R$. There are two families
$\cD_s$, $s=\kappa/2,\kappa$, with the same mean interval $[0,1]$,
the same unique endpoint laws $\delta_0,\delta_1$, identical radial
tail envelopes at every height, and
\[
 \{\nu|_{\R\setminus[0,1]}:\nu\in\cD_{\kappa/2}\}
 =\{\nu|_{\R\setminus[0,1]}:\nu\in\cD_\kappa\}.
\]
For $s=\kappa/2$ all tests are finite for every $\beta$.
For $s=\kappa$, $\mathcal J_\eps$ and $\mathcal H_\eps$ are finite
exactly when $\beta>1$, while $\cK_\eps$ is finite exactly when
$\beta>2$.
\end{example}

\begin{proof}
Write $A_j=2^j$, $q_j=A_j^{-(2+\kappa)}(\log A_j)^{-\beta}$
and $d_{j,s}=A_j^{-s}$. For all sufficiently large $j$ put
\begin{equation}\label{eq:atoms}
 \nu_{j,s}=q_j\delta_{-2A_j}+(1-q_j)\delta_{b_{j,s}},
 \qquad b_{j,s}=\frac{d_{j,s}+2A_jq_j}{1-q_j}.
\end{equation}
The mean is $d_{j,s}$, and $b_{j,s}\to0$ through positive values.
Choose a common $j_0$ so that $0<b_{j,s}<1$, $0<q_j<1$ and
both $q_j$ and $q_j/d_{j,s}$ decrease for $j\ge j_0$.
Adjoin $\delta_0,\delta_1$ and take the weakly closed convex hull
of these generators to form $\cD_s$. Since $\nu_{j,s}\to\delta_0$
weakly, the generator set is compact. Its probability mixtures
form the weakly closed convex hull. The mixture map is continuous
on the compact space of probability measures on the generator
set, and finite mixtures are dense in its image.

Keeping all mixing weights fixed when changing $s$ preserves the
entire restriction outside $[0,1]$. In particular both outward tail
envelopes agree at every nonnegative height. The radial envelope
equals one below height one by $\delta_1$ and coincides with the
left tail envelope above and at one. At $A_k$, $k\ge j_0$, it is
$q_k$, because the strict inequality $2A_j>A_k$ is equivalent to
$j\ge k$. By \eqref{eq:dyadic} the first-tail integral and the
quadratic-logarithmic moment are finite, while the moment of
order $1+1/\alpha$ is infinite. Means average under mixtures,
and every $\nu_{j,s}$ has mean strictly between zero and one.
Thus only $\delta_0$ and $\delta_1$ attain endpoint means.

On the left, at height $A=A_k$, every generator with deficit $d$
has tail at most both $q_k$ and $q_kd/d_{k,s}$. The bounds pass to
mixtures. The generator $\nu_{k,s}$ attains both bounds, so
\[
 \Psi_-(A,t)=q_k\min\{t,A/d_{k,s}\}.
\]
Since $A/d_{k,s}=A^{1+s}<T_k$, the $k$th term of
\eqref{eq:criterion} is
\[
 A q_k\bigl[A^{1+s}-1+
    A^{1+s}(1/\alpha-1-s)\log A\bigr]
 \asymp A^{s-\kappa}(\log A)^{1-\beta}.
\]
This proves both claims for $\cK_\eps$ and, by \eqref{eq:order},
the remaining claims for $s=\kappa/2$.

Take $s=\kappa$ and $a=\eps n^\alpha$. For a mixture $\mu$ with
left deficit $\delta>0$,
\begin{align*}
 \int_a^\infty Q_-(\mu,y)\min\{n,y/\delta\}\,dy
 &\le \delta^{-1}\int_a^\infty yQ_-(\mu,y)\,dy\\
 &\le \sup_{j:\,2A_j>a}\frac{2A_j^2q_j}{d_{j,\kappa}} .
\end{align*}
Indeed, a weight $v_j$ on $\nu_{j,\kappa}$ contributes at
most $2v_j A_j^2q_j\one_{\{2A_j>a\}}$ to the numerator and
$v_jd_{j,\kappa}$ to the deficit. The zero-deficit law has zero
tail. As $A_j^2q_j/d_{j,\kappa}=(\log A_j)^{-\beta}$, for
$\beta>1$ and all large $n$ the supremum is bounded by
$C(\log a)^{-\beta}$. Dividing by $n$ gives
$H_-(a,n)\le C_\eps/[n(\log n)^\beta]$, which is summable.

Conversely choose $A=A_k\in[2a,4a)$ and put weight
$v=a/(n d_{k,\kappa})$ on $\nu_{k,\kappa}$, with the rest at zero.
Here $v\le 4^\kappa a^{1+\kappa}/n\to0$ since
$\alpha(1+\kappa)<1$, so this is admissible for all large $n$.
The shifted threshold is $2a$, hence
\[
 J_-(a,n)\ge vq_k(2A-2a)
 =\frac{a(2A-2a)}{nA^2}(\log A)^{-\beta}
 \ge c_\eps n^{-1}(\log n)^{-\beta}.
\]
This proves divergence of $\mathcal J_\eps$ for $\beta\le1$.
The right side contributes zero throughout. Now use
\eqref{eq:order} to conclude.
\end{proof}

For $1<\beta\le2$ the second family separates two ways of taking
independent draws. One i.i.d.\ law per horizon gives a summable
maximal upper expectation. Allowing different laws at different
times makes that series diverge. Together with
Example~\ref{ex:three}, this proves the two strict implications in
Theorem~\ref{thm:scalar}.

\subsection{Sparse jumps and the absence of a terminal gap}
\label{sec:sparse}

\begin{example}\label{ex:sparse}
Keep the two point masses in Example~\ref{ex:three} and replace
\eqref{eq:three-tail} by the following assumption. The unbounded
part of the left tail of $\nu$ consists of atoms
at $-L_j$ of masses $p_j$, where $L_1>1$ and
$L_{j+1}\ge L_j^B$ for some $B>1/\alpha$. As before $\nu$ is
integrable, supported in $(-\infty,1]$ and has mean $1/2$.
All three tests are finite exactly when
$\sum_j p_jL_j^2\log L_j<\infty$.
\end{example}
\begin{proof}
Proposition~\ref{prop:finite} gives this characterization for
$\cK_\eps$. On the integer horizons
\[
 L_j\le n\le (L_j/(4\eps))^{1/\alpha}
\]
put weight $L_j/(2n)$ on $\nu$ and the rest at zero.
Here the weight is at most $1/2$ and the mean deficit is
$L_j/(4n)$. The shifted threshold is at most $L_j/2$, giving
\[
 J_-(\eps n^\alpha,n)\ge
 \frac{L_j}{2n}\,p_j\frac{L_j}{2}=\frac{p_jL_j^2}{4n}.
\]
Since $B>1/\alpha$, the upper endpoint is $o(L_{j+1})$,
so the intervals are eventually disjoint. Each has harmonic
mass $(1/\alpha-1)\log L_j+O_\eps(1)$ by integral comparison.
Thus finiteness of $\mathcal J_\eps$
forces the same moment. Apply \eqref{eq:order}.
\end{proof}

For instance, take $p_j=c/(j^2L_j^2)$, put $B_*=\sum_j p_jL_j$
and assign masses $1/2+B_*$ and $1/2-B_*-\sum_jp_j$ to one and
zero, respectively. These masses are nonnegative for small $c>0$
and give mean $1/2$.
The second moment is finite but $\log L_j\ge B^{j-1}\log L_1$
makes the quadratic-logarithmic moment infinite. A single atom
can be targeted throughout its own range of horizons.
The blocks in the proof of Theorem~\ref{thm:transfer}
place many jump sizes in overlapping ranges, which is what makes
a logarithmic loss possible.

\section{Single jumps and convex mean sets}\label{sec:polytope}

\subsection{A test using deterministic plans}

In $\R^d$ fix a deterministic plan
$\boldsymbol\nu=(\nu_1,\ldots,\nu_n)\in\cD^n$. Write
$m_i=\int z\,\nu_i(dz)$ and $D=\operatorname{diam}\Theta$. Set
\begin{equation}\label{eq:convex-sets}
 K_j=\sum_{k=1}^j(\Theta-m_k)=j\Theta-\sum_{k=1}^jm_k,
 \qquad B_j=\Theta+K_j,\qquad d_j(z)=\rho_{B_j}(z).
\end{equation}
The sums of sets are Minkowski sums. Each summand of $K_j$ contains
zero, so the sets increase with $j$. If the $i$th draw is $z$ and
the others equal their means, the distance at time $j\ge i$ is
$\rho_{K_j}(z-m_i)$. Replacing $m_i$ by the whole of $\Theta$
in the translate of $K_j$ gives
\begin{equation}\label{eq:single-offset}
 d_j(z)\le \rho_{K_j}(z-m_i)\le d_j(z)+D .
\end{equation}
Thus all $i\le j$ can be tested against the same set $B_j$.

Take either $\tau_i=i$ (prefix) or $\tau_i=n$ (terminal).
For a class $\mathcal P_n$ of plans, put
\begin{align}
 F_{\boldsymbol\nu,\tau}(x)&=\sum_{i=1}^n\nu_i\{z:d_{\tau_i}(z)>x\},
       \label{eq:plan-tail}\\
 U_n(a)&=\sup_{\boldsymbol\nu\in\mathcal P_n}
                \int_a^\infty F_{\boldsymbol\nu,\tau}(x)\,dx,\qquad
 C_n(a)=\int_a^\infty\sup_{\boldsymbol\nu\in\mathcal P_n}
                F_{\boldsymbol\nu,\tau}(x)\,dx .\label{eq:plan-cost}
\end{align}
The sum in \eqref{eq:plan-tail} may exceed one.
It is nonincreasing in $x$ and Borel in the plan and $x$,
by continuity of the means and integration of a Borel indicator.
The pointwise supremum in $C_n$ is nonincreasing in height and
hence measurable, even for an uncountable class of plans.
Both integrals are finite by
\eqref{eq:first-tail}, since $B_j$ contains $\Theta$.
A constant plan uses one law for all $n$ draws. The law may depend on $n$.

The choice of index in Table~\ref{tab:plans} reflects what can
happen after a jump. A maximum records the distance at once.
Feedback can also preserve that distance in conditional expectation
by choosing subsequent means on a supporting face. Both use the
prefix index. For a terminal sum under an independent product,
the whole list of means affects the distance.

\Needspace{14\baselineskip}
\begin{table}[!ht]
\caption{Single-jump tests. Use $U_n$ for upper expectation and $C_n$ for the Choquet integral.}
\smallskip
\label{tab:plans}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Sampling rule & Terminal distance $\Delta_n$ & Running maximum $M_n$\\
\midrule
Feedback & All plans, prefix & All plans, prefix\\
Independent product & Constant plans, terminal & All plans, prefix\\
One i.i.d.\ law per horizon & Constant plans, terminal & Constant plans, prefix\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Single-jump test]\label{thm:plans}
Assume \eqref{eq:first-tail} and $1/2<\alpha\le1$. Use
Table~\ref{tab:plans} and write $G_n=U_n$ or $C_n$ as indicated.
Use $\mathcal I$ for the operator of the selected sampling rule.
For every mean set in the model,
\begin{equation}\label{eq:plan-equivalence}
 \sum_{n\ge1} n^\gamma \mathcal I((Z_n-\eps n^\alpha)_+)<\infty
 \quad\Longleftrightarrow\quad
 \sum_{n\ge1} n^\gamma G_n(\eps n^\alpha)<\infty
 \qquad(\gamma>1/\alpha-3).
\end{equation}
For fixed sampling rule, payoff, operator and weight, finiteness
on either side at one positive threshold implies finiteness on
both sides at every positive threshold.
In particular, $\gamma=-1$ gives \eqref{eq:cm}.
\end{theorem}

For the terminal index, replace any plan by $n$ copies of its
average law $\bar\nu=n^{-1}\sum_i\nu_i\in\cD$. This leaves $B_n$
unchanged, and the tail sum is exactly $n\bar\nu\{d_n>x\}$
at every $x$. This identity holds for the single-jump tail sum
in either order of optimization. The distribution of the actual
sum need not be preserved. On the line, $B_n$ has right endpoint
$u+n\delta_+(\bar\nu)$. For the right tail alone, $U_n(a)/n$
is precisely $J_+(a,n)$, and likewise on the left. With both
tails it lies between the larger of the two tests and their sum.
For a prefix the average up to $i$ varies with $i$. A single
average over the horizon would lose this information.

\subsection{Proof of Theorem~\ref{thm:plans}}

The proof gives a finite-horizon comparison in addition to the
series test. We give its assumptions and constants explicitly.
In particular, the two-sided estimate \eqref{eq:jump-sandwich}
separates the deterministic cost from a summable error.
We first compare plans of different lengths. We then construct
a feedback rule for the lower bound. The upper bound uses
conditioning under the original strategy and a deterministic
comparison of the resulting conditional probabilities.

\stephead{Compression of a deterministic list}
Fix an integer $r\ge1$ and set $N=\lceil n/r\rceil$. Extend
the list to length $rN$ by repeating its last law. Average the
laws within each successive block of length $r$. The resulting
list belongs to $\cD^N$ by convexity and remains constant if the
original list was constant. Write hats for its sets and indices.
For $i$ in block $b$, $0\le r\widehat\tau_b-\tau_i<r$, for
either index rule. Averaging preserves the block sum of means
after multiplication by $r$, so
\[
 \widehat K_{\widehat\tau_b}
 =r^{-1}K_{r\widehat\tau_b}
 \subseteq r^{-1}K_{\tau_i}+\overline B(0,D).
\]
Indeed each extra summand contains zero and has radius at most $D$
about zero. Since $r^{-1}K_{\tau_i}\subseteq K_{\tau_i}$ and
$\Theta\subseteq m_i+\overline B(0,D)$, we obtain
\begin{equation}\label{eq:plan-compress}
 \widehat d_{\widehat\tau_b}(z)\ge
 \max\left\{d_{\tau_i}(z)-D,\,
   r^{-1}\rho_{K_{\tau_i}}\bigl(r(z-m_i)\bigr)-2D\right\}.
\end{equation}
For the first bound add $\Theta$ to the inclusion. For the second
bound replace $\Theta$ on the left by its containing ball about
$m_i$ on the right and scale the distance by $r$.

Each original law enters its block with weight $1/r$. Summing
the first comparison yields
$F_{\boldsymbol\nu,\tau}(x)\le
 rF_{\widehat{\boldsymbol\nu},\widehat\tau}(x/2)$ for $x\ge2D$.
The compressed list works for all heights at once. Therefore
$G_n(a)\le2rG_N(a/2)$ for $a\ge2D$ in either order of
optimization. For $\eta,\eta_0>0$, choose $r$ with
$r^\alpha>2\eta_0/\eta$. Then $\eta n^\alpha/2\ge\eta_0 N^\alpha$
eventually. Each $N$ occurs at most $r$ times and
$n^\gamma\asymp N^\gamma$ for fixed $r$, so the plan series is
independent of the positive threshold as regards finiteness.

\stephead{A moment bound forced by either series}
Write $a=\eps n^\alpha$ and
$R=\sup_{\theta\in\Theta}\norm\theta$. Choose
$L\ge16\max\{1,\eps,\sup_{\nu\in\cD}\int\norm z\,\nu(dz)\}$.
The path side dominates the terminal i.i.d.\ payoff, to which
\eqref{eq:bootstrap} applies. On the plan side,
$B_j\subseteq\overline B(0,(2n+1)R)$ for $j\le n$.
Thus $\norm z>Ln$ implies $d_j(z)-a\ge Ln/2$. Use a constant
plan and take the supremum over its law. Either series in
\eqref{eq:plan-equivalence} therefore forces
$\sum_n n^{\gamma+2}\overline F(Ln)<\infty$. Integration on
$[Ln,L(n+1)]$ yields
\[
 \Ch(\norm{X_1}^{\gamma+3})=(\gamma+3)
       \int_0^\infty t^{\gamma+2}\overline F(t)\,dt<\infty .
\]
Set $s=\min\{2,\gamma+3\}$. We have $1<s\le2$ and $\alpha s>1$.
For the conditional law $\nu_i$ chosen before draw $i$, put
$m_i=\int z\,\nu_i(dz)$ and $Y_i=X_i-m_i$. The radial moment
and bounded means give $E_{i-1}\norm{Y_i}^s\le V$ for some $V\ge1$,
uniformly in the strategy, time and history. The following
finite-horizon bounds use only this uniform moment estimate
in addition to the model assumptions.

\stephead{A lower bound by the first large jump}
Assume $12nV\le a^s$, which holds for all sufficiently large $n$.
At any $x\ge a$ a sum of at most $n$ such centered increments
exceeds $x$ in norm with probability at most $3nV/x^s$.
Indeed, writing $u=nV/x^s\le1/12$, truncation at $x$ removes
some increment with probability at most $u$. Its total predictable
drift has norm at most $ux$. The centered truncated sum has
second moment at most $ux^2$ by orthogonality. Hence the claimed
bound follows from $u+u/(1-u)^2\le3u$. This estimate also holds
conditionally for the remaining draws after a fixed history.

Fix a deterministic plan from Table~\ref{tab:plans} and write
$D_i=d_{\tau_i}(X_i)$. We show that
\begin{equation}\label{eq:plan-lower}
\begin{aligned}
 \mathbb E^*((Z_n-a)_+)&\ge \tfrac14\int_{4a}^\infty
                   F_{\boldsymbol\nu,\tau}(y)\,dy,\\
 \V(Z_n>x)&\ge \tfrac14 F_{\boldsymbol\nu,\tau}(4x),
                  \qquad x\ge a ,
\end{aligned}
\end{equation}
with the upper expectation and capacity of the chosen sampling rule.
For independent sampling or a feedback maximum, run the fixed plan.
For each $i$, require all $D_k$ with $k\ne i$ to be at most $4x$
and the centered sum through $\tau_i$ omitting $i$ to have norm
at most $x$. This event is independent of $X_i$ and has probability
at least $1-4u\ge1/2$ since $D_k\le\norm{Y_k}$. Intersecting it
with $D_i>4x$ gives disjoint events on which
$\Delta_{\tau_i}\ge D_i-x$ by \eqref{eq:single-offset}.
For the probability bound sum their probabilities. For the
expectation bound set $x=a$ and retain $(D_i-4a)_+$ on the
corresponding good event.

For a feedback terminal payoff use $\tau_i=i$. Follow the plan
through the first $D_i>4x$. Given $S_i=w$, project $w$ onto
$i\Theta$ and write the projection as $i\theta$. Then
\begin{equation}\label{eq:plan-freeze}
 \rho_{n\Theta}(w+(n-i)\theta)=\rho_{i\Theta}(w).
\end{equation}
Indeed $\langle w-i\theta,\theta'-\theta\rangle\le0$ for every
$\theta'\in\Theta$, so $n\theta$ is the new projection.
Use a law of mean $\theta$ for every remaining draw.
The choice can be made Borel. Projection is continuous, and
the continuous mean map on the compact metric space $\cD$ has
a Borel right inverse. To construct it, recursively cover each
compact cell by finitely many closed subcells of mesh tending
to zero. Choose the first subcell whose compact mean image
contains $\theta$. The successive representative points are Borel
functions of $\theta$ and converge to a law of the required mean.

For the $i$th draw require no earlier hit and a centered sum
through $i-1$ of norm at most $x$. Under the original plan, the
centered-sum bound costs at most $3u$. Earlier hits cost at most
$\sum_{k<i}P(\norm{Y_k}>4x)\le 4^{-s}u$. Thus the required past
has probability at least $1-4u$. The strategy agrees with
that plan on all prefixes without an earlier hit, so this
probability and the conditional law $\nu_i$ on that past are
unchanged. On this good past and a hit at $i$,
$\Delta_i\ge D_i-x$. At $x=a$, convexity
of the positive excess and \eqref{eq:plan-freeze} give
\[
 E[(\Delta_n-a)_+\mid\cF_i]\ge(\Delta_i-a)_+
                          \ge (D_i-4a)_+ .
\]
Summing over the disjoint first hits proves the first bound with
one strategy for the entire payoff. For the second bound fix $x$
separately. With conditional probability at least $1-3u$ the
remaining centered sum has norm at most $x$. In that case
$\Delta_n\ge D_i-2x>x$. Since $(1-4u)(1-3u)\ge1/4$, summation
proves the second bound. Taking the supremum in the first line
of \eqref{eq:plan-lower} gives $U_n(4a)/4$ as a lower bound.
In the second line take the supremum first and then integrate
in $x$ to obtain $C_n(4a)/16$.

\stephead{A predictable upper bound}
Fix a strategy $\pi$ and an integer $r\ge2$. For $x\ge a>0$ put
$h=x/(4r)$ and $W_i=Y_i\one_{\{\norm{Y_i}\le h\}}$. Outside
an event of probability at most $R_n(x)=2(4nV/h^s)^r$ we have
\begin{equation}\label{eq:plan-good}
 \max_{j\le n}\left\|\sum_{i\le j}W_i\right\|\le x/2,
 \qquad \#\{i:\norm{Y_i}>h\}<r .
\end{equation}
We include the truncation argument to keep the bound independent
of the dimension. Successive conditioning bounds the probability
of $r$ large draws by $\binom nr(V/h^s)^r$. For the first event
let $T_j$ be the partial sum of the $W_i$, stopped on first
exceeding $x/2$ in norm. For $1\le l\le r$ put
\[
 b_l=2(l-1)h,\qquad
 g_l(u)=\min\{1,h^{-2}(\norm u-b_l)_+^2\},\qquad g_0=1 .
\]
We claim that for an unstopped step from $u=T_{i-1}$,
\[
 E_{i-1}g_l(u+W_i)
 \le g_l(u)+(4V/h^s)g_{l-1}(u).
\]
When $\norm u\le b_l-h$ the left side is zero. Otherwise
$g_{l-1}(u)=1$. If $g_l(u)=1$ the claim follows at once.
In the remaining case let $w$ be the residual from projecting
$u$ onto the closed ball of radius $b_l$. Then $\norm w<h$.
Comparing $u+W_i$ with the same point of that ball gives
\[
 g_l(u+W_i)\le g_l(u)+h^{-2}
       \bigl(2\langle w,W_i\rangle+\norm{W_i}^2\bigr).
\]
Use $\norm{E_{i-1}W_i}\le Vh^{1-s}$ and
$E_{i-1}\norm{W_i}^2\le Vh^{2-s}$. This proves the claim even
with $3V/h^s$ in the last case. For a stopped step the bound is
automatic. Since $g_l(0)=0$ for $l\ge1$, the recursion gives
$Eg_l(T_j)\le(4jV/h^s)^l$ by induction on $j$, using
$(j-1)^l+(j-1)^{l-1}\le j^l$ for $j,l\ge1$.
A crossing gives $g_r(T_n)=1$ because $b_r+h<x/2$.
This proves \eqref{eq:plan-good} with the stated error.

On a crossing of $x$ at $j$ take $j=n$ for a terminal event and
any crossing time for a maximum. Let
$H=\{i\le j:\norm{Y_i}>h\}$. On \eqref{eq:plan-good} the
identity $\Delta_j=\rho_{K_j}(\sum_{i\le j}Y_i)$ and convexity give
\[
 x/2<\rho_{K_j}\Bigl(\sum_{i\in H}Y_i\Bigr)
     \le r^{-1}\sum_{i\in H}\rho_{K_j}(rY_i).
\]
The last step averages the vectors $rY_i$ together with $r-|H|$
zeros. Some $i\in H$ satisfies $\rho_{K_{\tau_i}}(rY_i)>x/2$
since $K_i\subseteq K_j$ in the prefix case.

Take the union over all deterministic indices $i\le n$, dropping
the crossing time and the restriction $i\in H$. For each fixed $i$
condition the event $\rho_{K_{\tau_i}}(rY_i)>x/2$ on $\cF_{i-1}$.
For a prefix, $K_i$ uses $m_1,\ldots,m_i$, all known by that
time. A terminal index is used only for a list fixed in advance.
With $\boldsymbol\nu$ the possibly random list of conditional
laws, define
\[
 L_{\boldsymbol\nu}(x)=\sum_{i=1}^n
 \nu_i\{z:\rho_{K_{\tau_i}}(r(z-m_i))>x/2\}.
\]
The union bound and conditioning give
\begin{equation}\label{eq:plan-predict}
 P_\pi(Z_n>x)\le R_n(x)+E_\pi L_{\boldsymbol\nu}(x).
\end{equation}

\stephead{Integration and optimization}
Assume $a\ge8rD$. On each realized list, the second estimate
in \eqref{eq:plan-compress} gives
$L_{\boldsymbol\nu}(x)\le r F_{\widehat{\boldsymbol\nu},\widehat\tau}(x/(4r))$
for $x\ge a$. Indeed $x/(2r)-2D\ge x/(4r)$, so each event in the
conditional sum is covered by the event for its compressed block.
Each law has weight at least $1/r$ in its block average. For a
nonconstant independent terminal plan also apply the terminal
averaging identity after Theorem~\ref{thm:plans}.
The compression uses the whole list, which need only be known
after the experiment. It bounds a sum of conditional probabilities
already formed in \eqref{eq:plan-predict}.

For fixed $\pi$ the list does not vary with the integration height
and $L_{\boldsymbol\nu}(x)$ is jointly Borel in the path and $x$
by the kernel integration rule. Thus
\begin{align*}
 \int_a^\infty E_\pi L_{\boldsymbol\nu}(x)\,dx
 &=E_\pi\int_a^\infty L_{\boldsymbol\nu}(x)\,dx\\
 &\le 4r^2 E_\pi\int_{a/(4r)}^\infty
             F_{\widehat{\boldsymbol\nu},\widehat\tau}(y)\,dy
 \le 4r^2 U_N(a/(4r)).
\end{align*}
Only now take the supremum over $\pi$. For the Choquet integral
the pointwise bound by $r\sup_{\boldsymbol\lambda\in\mathcal P_N}
F_{\boldsymbol\lambda,\widehat\tau}(x/(4r))$ instead gives
$4r^2 C_N(a/(4r))$ on integration.

Write $P_n(a)=\mathcal I((Z_n-a)_+)$. Combining these bounds with
\eqref{eq:plan-lower}, for $12nV\le a^s$ and $a\ge8rD$, $a>0$, gives
\begin{equation}\label{eq:jump-sandwich}
\begin{aligned}
 \tfrac1{16}G_n(4a)&\le P_n(a)
   \le 4r^2G_N(a/(4r))+\frac{2[4nV(4r)^s]^r}{sr-1}\,a^{1-sr}.
\end{aligned}
\end{equation}
The last term is $\int_a^\infty R_n(x)\,dx$. With $a=\eps n^\alpha$
both size conditions hold eventually. Choose $r$ so that
$r(\alpha s-1)>\gamma+1+\alpha$. The error after weighting has
exponent $\gamma+\alpha-r(\alpha s-1)<-1$. For the plan term
use $a/(4r)\ge(\eps/(4r))N^\alpha$ and sum in groups of at most
$r$ horizons. Threshold invariance on the plan side and the
two bounds now give both implications of Theorem~\ref{thm:plans}
at arbitrary positive thresholds. \hfill$\square$

\subsection{The linear boundary and the role of harmonic weights}

\begin{corollary}[Linear boundary]\label{thm:linear}
For $\alpha=1$ and $\gamma>-2$, all twelve series on the left of
\eqref{eq:plan-equivalence} are characterized by
$\Ch(\norm{X_1}^{\gamma+3})<\infty$. In particular,
\eqref{eq:cm} requires precisely the radial second Choquet moment.
\end{corollary}
\begin{proof}
The common moment bound in the proof of Theorem~\ref{thm:plans}
gives necessity. For sufficiency, put
$R=\sup_{\theta\in\Theta}\norm\theta$. Since $B_j$ contains $\Theta$,
$F_{\boldsymbol\nu,\tau}(x)\le n\overline F(x/2)$ for $x\ge2R$,
uniformly over plans. For an integer $n_0\ge\max\{1,2R/\eps\}$, Tonelli's theorem gives
\[
 \sum_{n\ge n_0} n^\gamma G_n(\eps n)
 \le 2\int_0^\infty \overline F(y)
          \sum_{n\le 2y/\eps}n^{\gamma+1}\,dy
 \le C_{\eps,\gamma}\int_0^\infty y^{\gamma+2}\overline F(y)\,dy.
\]
Here $\gamma+1>-1$, and the last integral equals the stated moment
divided by $\gamma+3$. Apply Theorem~\ref{thm:plans}.
\end{proof}

At $\alpha=1$, any orthonormal basis suffices for every mean
set, by the coordinate union bound for the radial moment.

\emph{Recovering the scalar tests.}
Fix one side and suppress its sign. Denote the one-sided costs
for constant plans by $U_n^{\rm end}$ and $U_n^{\rm pre}$, and
let $C_n$ be any one-sided Choquet cost in Table~\ref{tab:plans}.
For $a\ge2\bar\delta$ we have $U_n^{\rm end}(a)=nJ(a,n)$ and
\begin{equation}\label{eq:scalar-plans}
 \tfrac14 H(2a,n)\le U_n^{\rm pre}(a)/n\le H(a,n),\qquad
 \tfrac14 K(2a,n)\le C_n(a)/n\le 6K(a,n).
\end{equation}
For a fixed law of deficit $\delta$ the one-sided prefix integral is
\[
 \sum_{i=1}^n\int_{a+i\delta}^\infty Q(\nu,y)\,dy
 =\int_a^\infty Q(\nu,y)\,\#\{1\le i\le n:i\delta\le y-a\}\,dy .
\]
The count equals $n$ for $\delta=0$. Otherwise it is
$\min\{n,\lfloor(y-a)/\delta\rfloor\}\le\min\{n,y/\delta\}$.
For $y\ge2a$ we have $(y-a)/\delta\ge y/(2\delta)\ge 2$,
so taking the integer part costs at most a factor of two.
Taking the supremum after integration gives the first pair of bounds.

For the lower bound on $C_n$, even constant terminal plans give
\[
 \sup_\nu nQ(\nu,x+n\delta(\nu))
 \ge \sup_{\delta(\nu)\le x/n}nQ(\nu,2x)
 \ge \tfrac12\Psi(2x,n),
\]
by mixing each law feasible at $2x/n$ in \eqref{eq:mean-layer}
equally with an endpoint-mean law. Integrating in $x$ from $a$
to infinity gives the factor $1/4$.
For the upper bound take an arbitrary prefix plan and put $D_i=\sum_{k\le i}\delta(\nu_k)$.
Group indices into $I_A=\{i:A\le x+D_i<2A\}$, where
$A=2^j x$, $j\ge0$. For $i\in I_A$,
\[
 Q(\nu_i,x+D_i)\le \Psi(A,n)\bigl(1/n+\delta(\nu_i)/A\bigr),
 \qquad \sum_{i\in I_A}\delta(\nu_i)\le 2A .
\]
Here $Q(\nu_i,x+D_i)\le Q(\nu_i,A)$ and the last index in a
nonempty group has $D_i<2A$. As $|I_A|\le n$, the sum over all
groups is at most $3\sum_{j\ge0}\Psi(2^jx,n)$, also an upper bound
for terminal plans since $D_n\ge D_i$. Integrate in $x$ and use
$\sum_{j\ge0}2^{-j}=2$ to get \eqref{eq:scalar-plans}.
The two-sided costs
lie between the larger one-sided cost and the sum. Thus all six
scalar Choquet series in Theorem~\ref{thm:plans} use the test
$\sum_{\sigma,n}n^{\gamma+1}K_\sigma(\eps n^\alpha,n)<\infty$.
The change of threshold in the lower bound is harmless by
threshold invariance for the plan costs.

\begin{corollary}[Power weights]\label{cor:power}
Fix $1/2<\alpha<1$. For $\gamma>-1$ in one dimension, all twelve
series in \eqref{eq:plan-equivalence} converge exactly when
\[
 \sum_{\sigma=+,-}\sum_{n\ge1} n^{\gamma+1}
                   J_\sigma(\eps n^\alpha,n)<\infty .
\]
For $1/\alpha-3<\gamma<-1$, in every finite dimension the terminal
and maximal upper-expectation series for one i.i.d.\ law per
horizon are equivalent. Thus among powers
$\gamma>1/\alpha-3$, only $\gamma=-1$ admits both strict
separations of Theorem~\ref{thm:scalar} over the class of scalar families.
\end{corollary}
\begin{proof}
Write $a_n=\eps n^\alpha$. For $\gamma>-1$ the displayed test
is equivalent to the weakest series by Theorem~\ref{thm:plans}
and the terminal averaging identity. It remains to bound
the maximal feedback Choquet series. Suppress the side index.
For $T=(y/\eps)^{1/\alpha}\ge2$ the sum of $n^\gamma$ over
$n\le T$ is $O_\gamma(T^{\gamma+1})$, and the range
$T/2\le n\le T$ alone contributes at least $c_\gamma T^{\gamma+1}$.
Since $\Psi(y,\cdot)$ is nondecreasing and
$\Psi(y,T/2)\ge\Psi(y,T)/2$,
\[
 \sum_{n\le T} n^\gamma\Psi(y,n)
 \le C_\gamma\sum_{T/2\le n\le T} n^\gamma\Psi(y,n).
\]
The last range means $a_n\le y\le 2^\alpha a_n$.
Integrating in $y$, with the bounded range $T<2$ contributing $O(1)$,
gives
\begin{align*}
 \sum_n n^\gamma\int_{a_n}^\infty\Psi(y,n)\,dy
 &\le O(1)+C_\gamma\sum_n n^\gamma
                      \int_{a_n}^{2^\alpha a_n}\Psi(y,n)\,dy\\
 &\le O(1)+C\sum_n n^{\gamma+1}J(a_n/2,n).
\end{align*}
For the last step, the mixture argument in
Section~\ref{sec:logproof} with $a_n/4$ in place of $a_n$ and $A=y$ gives
$y\Psi(y,n)\le16nJ(a_n/2,n)$ for $y\ge a_n$. The integral of
$1/y$ over the displayed interval is $\alpha\log 2$.
By threshold invariance for the weakest series, the right side
is finite. Now \eqref{eq:scalar-plans} and Theorem~\ref{thm:plans}
give convergence of the maximal feedback Choquet series.

For $1/\alpha-3<\gamma<-1$ use $U_n^{\rm pre}$ and $U_n^{\rm end}$
for the two constant-plan costs in $\R^d$. For each fixed law
the $i$th prefix contribution at $a_n$ is
bounded by its contribution at $a_i\le a_n$. Under that law this
last quantity is $1/i$ times its entire terminal cost at horizon
$i$. Taking the supremum separately at each $i$ gives
\[
 U_n^{\rm pre}(a_n)\le\sum_{i\le n}\frac{U_i^{\rm end}(a_i)}i .
\]
Sum with weight $n^\gamma$ and use
$\sum_{n\ge i}n^\gamma\le C_\gamma i^{\gamma+1}$.
Theorem~\ref{thm:plans} proves the claim, the reverse implication
being immediate. The strict separations at $\gamma=-1$ were
proved in Section~\ref{sec:examples}.
\end{proof}

\subsection{Exactly when finitely many projections suffice}
\label{sec:geometry}

For a unit vector $w$ write $h(w)=\max_{\theta\in\Theta}\langle w,\theta\rangle$
and $I_w=[-h(-w),h(w)]$. Let $\cD_w$ consist of the laws of
$\langle w,X\rangle$ induced by $\cD$, let $\V_w$ be its feedback
capacity, and let $M_{w,n}$ denote the maximum of the distances
of the projected partial sums from $jI_w$ at times $j\le n$.
Projection preserves weak compactness and convexity, commutes with
taking means, and cannot increase the radial tail. Thus $\cD_w$ satisfies
the scalar hypotheses with mean interval $I_w$.

Fix $1/2<\alpha<1$ and put $p=1/\alpha$ throughout this subsection.
We distinguish two questions. Can a finite list of unit directions
be chosen using only $\Theta$? When may the choice depend on
the tails and means of the given family? For the second question,
write $m(\nu)=\int z\,\nu(dz)$ and
$\delta_w(\nu)=h(w)-\langle w,m(\nu)\rangle$.
A jump of height $t$ is comparable to the boundary at time
$n\asymp t^p$. Over this time the accumulated deficit of a
constant law is of order at most $t$ if
$\delta_w(\nu)=O(t^{1-p})$. For a nonnegative function $L$ set
\begin{equation}\label{eq:near-face}
 Q_w^L(t)=\sup_{\nu\in\cD:\,\delta_w(\nu)\le L(t)t^{1-p}}
           \nu\{z:\langle w,z\rangle>h(w)+t\}.
\end{equation}
When $L=0$, the means in this supremum lie on the supporting
face. Proposition~\ref{prop:faces} will compare the radial tail
with finitely many such directional tails. It allows any bounded
$L$ and shows why the scale $t^{1-p}$ is sharp even for a ball.

\Needspace{21\baselineskip}
\begin{theorem}[Finite projections]\label{thm:projection}
Fix $1/2<\alpha<1$ and a nonempty compact convex set
$\Theta\subset\R^d$. Consider all families satisfying the model
assumptions with mean set exactly $\Theta$. The following are equivalent.
\begin{enumerate}
\item $\Theta$ is a polytope, possibly of lower dimension.
\item A finite set of unit directions depending only on $\Theta$
suffices for every family and every cell in Table~\ref{tab:criteria}.
For each $\eps>0$, convergence of the vector series
\eqref{eq:cm} is equivalent to convergence of the corresponding
scalar series in all these directions.
\item For every family satisfying
\begin{equation}\label{eq:disk-uniform}
 \lim_{N\to\infty}\sup_{\norm w=1}
 \sum_{n\ge N}\frac1n C_{\V_w}\bigl((M_{w,n}-\eps n^\alpha)_+\bigr)
 =0\qquad\text{for every }\eps>0,
\end{equation}
the terminal i.i.d.\ upper-expectation series for $\Delta_n$
converges at some positive threshold.
\end{enumerate}
If $\Theta$ is not a polytope, one family satisfies
\eqref{eq:disk-uniform} and
\begin{equation}\label{eq:disk-fail}
 \sum_{n\ge1}\frac1n\mathbb E^*_{\mathrm{iid}}
       \bigl((\Delta_n-\eps n^\alpha)_+\bigr)=\infty
                   \qquad\text{for every }\eps>0 .
\end{equation}
This family can be chosen so that all its laws have $C^\infty$
densities relative to the affine hull of $\Theta$ and
$\Ch(\norm{X_1}^s)<\infty$ for every $0<s<1+1/\alpha$.
\end{theorem}

\begin{proof}
\emph{Polytopes.}
Choose supporting half-spaces with unit normals $w_1,\ldots,w_m$
whose intersection is $\Theta$, including opposite pairs for
affine equalities. For each deterministic plan the interval in
\eqref{eq:convex-sets} for its projection along $w_k$ is the
projection of $B_j$. Denote the scalar distance to this interval by
$d_{j,k}$. Since $B_j=(j+1)\Theta-\sum_{i\le j}m_i$, applying
Hoffman's bound \citep{Hoffman52} to
$(z+\sum_{i\le j}m_i)/(j+1)$ and multiplying by $j+1$ yields
\[
 \max_k d_{j,k}(\langle w_k,z\rangle)\le d_j(z)
       \le C\max_k d_{j,k}(\langle w_k,z\rangle).
\]
The first inequality is contraction. In the second, each scaled
constraint violation is bounded by the corresponding scalar
distance, and $C$ depends only on the chosen normals.

Write $G_{n,k}$ for the projected cost in \eqref{eq:plan-cost}.
Every deterministic scalar plan lifts by choosing a preimage of
each distinct law, so constant plans lift to constant plans. This
finite choice requires no selection on the space of histories.
For either order of optimization we obtain
\[
 \max_k G_{n,k}(a)\le G_n(a)\le C\sum_{k=1}^m G_{n,k}(a/C).
\]
Indeed, for the upper bound first take a union over the normals
at each height for the same plan. For $U_n$ integrate before
taking the supremum, and for $C_n$ take it at each height. Theorem~\ref{thm:plans},
including threshold invariance, proves part 2. This implies part 3
since \eqref{eq:disk-uniform} implies convergence of each projected
maximal feedback Choquet series and hence of the corresponding
terminal i.i.d.\ upper-expectation series.

\emph{Finding directions.}
Suppose $\Theta$ is not a polytope. Translate a relative interior
point to zero and work in the resulting linear span $E$. We will
construct laws supported on $E$. Translation of the law and mean
set together preserves all distances and finiteness of the stated
radial moments. For an ambient unit vector $w$ let $c$ be the norm
of its orthogonal projection onto $E$. If $c=0$ all projected
distances vanish. Otherwise the scalar family is a dilation by
$c\le1$ of that for the normalized projection. Rescaling histories
by $1/c$ transports the scalar strategies, and the distances scale
by $c$. It therefore suffices to prove the uniform bound on the
unit sphere of $E$.

Infinitely many distinct unit vectors occur as unique outer normals
at boundary points. Indeed, the gauge
$g(z)=\inf\{t>0:z\in t\Theta\}$ is convex and Lipschitz since
$\Theta$ contains a ball about zero. Its differentiability points
are dense by Rademacher's theorem. For a nonzero such point $z$,
let $u$ be any outer unit normal at $z/g(z)$. Then
$\langle u,x\rangle/h(u)\le g(x)$ for all $x$, with equality at
$z$, so $u/h(u)=\nabla g(z)$ and $u$ is unique. If only finitely
many such normals occurred, $g$ would equal the maximum of their
normalized linear forms on a dense set and hence everywhere.
Its unit ball would be a polytope.

Take an accumulation point $v$ of these normals and choose
$u_k$ from them with $0<r_k=\norm{u_k-v}$ and
$r_{k+1}\le r_k/4$. For each $k\ge1$ fix a point
$\theta_k\in\partial\Theta$ with unique unit normal $u_k$.
The open spherical caps $O_k=\{w:\norm{w-u_k}<r_k/4\}$ are disjoint
since $3r_k/4<\norm{w-v}<5r_k/4$ on $O_k$.
Uniqueness and compactness give
\begin{equation}\label{eq:direction-gap}
 \delta_k(w)=h(w)-\langle w,\theta_k\rangle,\qquad
 \eta_k=\min_{\substack{w\in E,\ \norm w=1\\w\notin O_k}}\delta_k(w)>0 .
\end{equation}

\emph{A family with smooth densities.}
Choose $A_k$ successively, starting above
$4(1+\sup_{\theta\in\Theta}\norm\theta)$, so that
\begin{equation}\label{eq:direction-scale}
 A_{k+1}\ge4A_k,\qquad R_k:=A_k^{p-1}\eta_k\ge2^k .
\end{equation}
This is possible since $p>1$. Put $q_k=1/(kA_k^{1+p})$ and
$b_k=q_kA_k/(1-q_k)<1$. Let $W$ have a rotationally invariant
$C^\infty$ density supported in the ball of radius $1/4$.
Let $\mu_k$ be the law obtained by choosing between
\[
 \theta_k+A_k(u_k+W)\quad\text{with probability }q_k,
 \qquad
 \theta_k-b_k u_k+W\quad\text{with probability }1-q_k,
\]
independently of $W$. Its mean is $\theta_k$.
Let $\cD$ consist of all probability mixtures of the $\mu_k$
and the laws of $\theta+W$ for $\theta\in\Theta$. This set of
generators is weakly compact. Indeed, along any subsequence with
$k\to\infty$ and $\theta_k\to\theta$, we have $q_k,b_k\to0$ and
$\mu_k$ converges weakly to the law of $\theta+W$. Probabilities
on the compact generator set form a weakly compact space. Testing
against bounded continuous functions shows that the mixture map is
continuous, so its image $\cD$ is weakly compact and convex.

The small components have uniformly bounded support, and the large
component at $k$ has norm at most $2A_k$. For all large $t$,
\[
 \overline F(t)\le\sup_{2A_k>t}q_k
             \le\sum_k q_k\one_{\{2A_k>t\}} .
\]
Integrating against $s t^{s-1}\,dt$ gives every stated moment since
$\sum_k q_k A_k^s<\infty$ for $0<s<1+p$. Thus means commute with
mixtures and fill exactly $\Theta$. If $f$ is the density of $W$ on
$E$, the large components have densities of the form
$A_k^{-\dim E} f((\,\cdot-z_k)/A_k)$ with $z_k=\theta_k+A_k u_k$.
All other components have translated densities. Derivatives of
every fixed order are bounded uniformly over these components,
so dominated differentiation gives smooth mixture densities.

\emph{Vector divergence.}
Fix $\eps>0$ and put $c=(4\eps)^{-p}$. The integer blocks
$cA_k^p/2\le n\le cA_k^p$ are disjoint.
Take $n$ independent copies of $\mu_k$ on block $k$.
Since $nq_k\le c/(kA_k)$, the event of exactly one draw from the
large component has probability $nq_k(1-q_k)^{n-1}\ge nq_k/2$ for
large $k$. Conditional on this event the mean of $S_n$ is
$n\theta_k+(A_k-(n-1)b_k)u_k$. The supporting hyperplane at
$n\theta_k$ gives distance $A_k-(n-1)b_k\ge A_k/2$ both in the
vector problem and in projection along $u_k$, since $nb_k=O(1/k)$.
As $\eps n^\alpha\le A_k/4$, Jensen's inequality for the positive
part of the distance minus the threshold gives a conditional
expected excess of at least $A_k/4$. Each of the at least
$cA_k^p/4$ horizons in a sufficiently late block thus contributes
at least $q_k A_k/8$ after division by $n$. Summing over the block
gives at least $c' q_k A_k^{1+p}=c'/k$, proving \eqref{eq:disk-fail}.

\emph{Uniform convergence for fixed directions.}
For a unit $w$ in $E$, consider the right tail of $\cD_w$.
For all sufficiently large $y$, uniformly in $w$, the profile
in \eqref{eq:profile} satisfies
\[
 \Psi_{w,+}(y,n)\le
 \sum_{k:\,2A_k>y} q_k\min\{n,y/\delta_k(w)\}.
\]
The bounded components cannot contribute. For each projected law,
fix a preimage $\nu$ in $\cD$ and a mixture representation of $\nu$.
Omit terms of zero weight. If $\mu_k$ has weight $\lambda_k$,
then $\delta_w(\nu)\ge\lambda_k\delta_k(w)$ by linearity of the
mean and nonnegativity of all deficits. Thus
$\lambda_k\min\{n,y/\delta_w(\nu)\}\le\min\{n,y/\delta_k(w)\}$,
also for zero deficits.

Fix $\eta>0$ and integrate from $\eta n^\alpha$. After division
by $n$ the term indexed by $k$ vanishes for $n>T_k=(2A_k/\eta)^p$.
For $w\notin O_k$, put $H_k=2A_k/\eta_k$. The total contribution
from this index, starting at any sufficiently large horizon, is at most
\begin{equation}\label{eq:off-cap}
 2q_k A_k\sum_{n\le T_k}
         \min\{1,2A_k/(n\eta_k)\}
 \le C_\eta\frac{\log(e+R_k)}{kR_k}\le C'_\eta 2^{-k}.
\end{equation}
Indeed $\min\{1,H_k/n\}\le2H_k/(H_k+n)$, whose sum is at most
$2H_k\log(1+T_k/H_k)$ by integral comparison. Here
$T_k/H_k=2^{p-1}\eta^{-p}R_k$ and $q_k A_k H_k=2/(kR_k)$.
The last inequality follows from \eqref{eq:direction-scale}
since $\log(e+R)/R$ decreases for $R>0$.

There is at most one index with $w\in O_k$. For this index
$n^{-1}\min\{n,y/\delta_k(w)\}\le1$. The corresponding contribution is at most
\begin{equation}\label{eq:inside-cap}
 2q_k A_k\sum_{n\le T_k}1\le 2(2/\eta)^p q_k A_k^{1+p}=2(2/\eta)^p/k .
\end{equation}
Put $k_N=\min\{k:2A_k>\eta N^\alpha\}$. Only $k\ge k_N$ can
contribute for $n\ge N$, and $k_N\to\infty$ since every fixed
finite set of scales eventually lies below $\eta N^\alpha$.
By nonnegativity we can sum first over $n$ for each $k$. The
exceptional term in \eqref{eq:inside-cap}, if present, costs
at most $2(2/\eta)^p/k_N$ independently of $w$. Summing
\eqref{eq:off-cap} over all remaining indices gives
\[
 \sup_{\substack{w\in E\\\norm w=1}}
 \sum_{n\ge N}\frac1n\int_{\eta n^\alpha}^{\infty}
                    \Psi_{w,+}(y,n)\,dy
 \le C_\eta\left(\frac1{k_N}+\sum_{k\ge k_N}2^{-k}\right)
 \longrightarrow 0 .
\]
Replacing $w$ by $-w$ covers the left tail. The projected mean widths
and second moments are uniformly bounded since $2<1+p$.
Thus \eqref{eq:upper-integral} applies with a common starting height
and constants. Choose $r(2\alpha-1)>\alpha$ and $\eta=\eps/(2r)$.
The remainder after division by $n$ is
$O(n^{\alpha-1-r(2\alpha-1)})$ uniformly in $w$. A union bound
over the two signs now gives \eqref{eq:disk-uniform}. Together
with \eqref{eq:disk-fail} this disproves part 3 for every
nonpolytope.
\end{proof}

The order of optimization in \eqref{eq:disk-uniform} matters.
For the same family, the block lower bound along $u_k$ gives
\[
 \sum_{n\ge1}\frac1n\sup_{\norm w=1}
 C_{\V_w}\bigl((M_{w,n}-\eps n^\alpha)_+\bigr)=\infty
 \qquad(\eps>0).
\]
Here the direction can change with the horizon.

In the positive direction, if $\cD$ is finitely generated then
$\Theta$ is the convex hull of the generator means.
Theorems~\ref{thm:projection} and~\ref{thm:scalar} reduce the
twelve series to finitely many scalar tests. Proposition~\ref{prop:finite}
applies to the projected generators, as does
Corollary~\ref{cor:finite-tail} under its tail hypothesis.
The two logarithmic orders in Theorems~\ref{thm:transfer}
and~\ref{thm:number} hold over the class of polytopes as well.
For the law count, the comparison is with the unrestricted
product maximum. Each projected product lifts by choosing one
preimage per distinct law. Distances contract under projection,
so the premises pass to every defining direction. Apply the
scalar results and part 2. Sharpness follows by embedding the
scalar examples in a line.

\Needspace{12\baselineskip}
\begin{remark}[Angular smoothness on a ball]\label{rem:angular}
For the unit ball in dimension $d\ge2$, take $\theta_k=u_k$.
Write $Q_\nu(w,y)=\nu\{z:\langle w,z\rangle>1+y\}$.
For each integer $l\ge0$ the same example satisfies
\[
 \lim_{y\to\infty} y^{1+p}\sup_{\nu\in\cD}
             \|Q_\nu(\cdot,y)\|_{C^l(\mathbb S^{d-1})}=0 .
\]
For the norm one can take the infimum over smooth ambient
extensions of the maximum of their derivative bounds through order
$l$ on the sphere, including order zero. On a finite cover by
relatively compact sphere charts the chain rule bounds the usual
chart norm by a constant times this infimum.
If $G$ is the right tail of the first coordinate of $W$, then
at large $y$,
\[
 Q_{\mu_k}(w,y)=q_k G\left(
     \frac{y+1-\langle w,u_k\rangle}{A_k}-\langle w,u_k\rangle
                        \right).
\]
The coordinate density is smooth with compact support, so all
derivatives of $G$ are bounded. Positive-order angular derivatives
of its displayed argument are bounded independently of $k,y$.
Consequently the $C^l$ norm is at most $C_lq_k$, and it vanishes
for $2A_k\le y$. These bounds justify differentiation of mixtures
term by term. The scaled norm for each mixture is bounded by
$C'_l\sup_{2A_k>y}1/k$ since $y^{1+p}q_k\le 2^{1+p}/k$
whenever $2A_k>y$. The bound tends to zero. Here the supremum
over laws is taken after differentiation.
\end{remark}

\Needspace{12\baselineskip}
\begin{proposition}[A sharp deficit scale for a given family]\label{prop:faces}
Let $1/2<\alpha<1$. Suppose that for some unit vectors $w_1,\ldots,w_N$,
positive $C,c$ and a bounded nonnegative $L$,
\begin{equation}\label{eq:face-cover}
 \overline F(t)\le C\sum_{j=1}^N Q_{w_j}^L(ct)
 \qquad\text{for all large }t .
\end{equation}
For each cell, convergence of \eqref{eq:cm} is equivalent both to
convergence of the corresponding scalar series in \emph{all}
the listed directions and to $\Ch(\norm{X_1}^{1+p})<\infty$.
For each $d\ge2$ and each nonnegative $L$ with $L(t)\to\infty$,
there is a family with the unit ball in $\R^d$ as mean set satisfying \eqref{eq:face-cover}
with just one direction, yet both \eqref{eq:disk-uniform}
and \eqref{eq:disk-fail} hold.
\end{proposition}

\begin{proof}
\emph{Bounded allowance.}
Suppose the projected series in the chosen cell converge in all
listed directions. In each direction the weakest projected series
then converges, so by Theorem~\ref{thm:scalar},
$\sum_n J_+(\eps n^\alpha,n)<\infty$ for all $\eps>0$.
Fix $B\ge\sup L$ and choose $\eps$ with $(2\eps)^p\ge4B$.
For $a_n=\eps n^\alpha$, every law feasible for $Q_w^L(2a_n)$
has $n\delta_w(\nu)\le nB(2a_n)^{1-p}\le a_n/2$.
Integrating its right tail from $3a_n/2$ to $2a_n$ and then
taking the supremum gives
\[
 J_+(a_n,n)\ge (a_n/2)Q_w^L(2a_n).
\]
With $t_n=2a_n/c$, the cover \eqref{eq:face-cover} now yields
$\sum_n n^\alpha\overline F(t_n)<\infty$. Indeed the sum over
directions is finite. Since $t_{n+1}^p=O(n)$ and
$t_{n+1}-t_n=O(n^{\alpha-1})$,
\[
 \int_{t_n}^{t_{n+1}}t^p\overline F(t)\,dt
 \le t_{n+1}^p(t_{n+1}-t_n)\overline F(t_n)
 \le C' n^\alpha\overline F(t_n).
\]
This proves the radial moment condition without any regularity
assumption on $L$.

Conversely, $F_{\boldsymbol\nu,\tau}(x)\le n\overline F(x/2)$ for
large $x$. Summing the integrated bound with weight $1/n$ counts
at most $(2t/\eps)^p$ horizons at tail height $t$, so the radial
moment gives vector convergence by Theorem~\ref{thm:plans}.
Vector convergence implies projected convergence by the first cost
inequality in the proof of Theorem~\ref{thm:projection}, which uses
only contraction and lifting and applies to every mean set.

\emph{Diverging allowance.}
Fix a unit vector $v$ and $y_0$ with $L(y)\ge1$ for $y\ge y_0>0$.
Splitting at $\sqrt A$, for $A$ sufficiently large we obtain
\[
 \inf_{y_0\le y\le A} L(y)(A/y)^{p-1}
 \ge \min\left\{A^{(p-1)/2},\inf_{y\ge\sqrt A} L(y)\right\}
 \longrightarrow\infty .
\]
In the ball construction take $A_k$ growing at least fourfold,
large enough that this infimum at $A=A_k$ is at least $2^{k+4}$.
Require also that $s_k=2^{k+4}A_k^{1-p}\le1/16$ and
$s_{k+1}\le s_k/16$. These requirements are compatible since
$p>1$. Fix a unit vector $e$ orthogonal
to $v$ and take
$\theta_k=u_k=(1-s_k)v+\sqrt{2s_k-s_k^2}\,e$.
These are unit vectors with $1-\langle v,u_k\rangle=s_k$.
The caps of chordal radius
$\norm{v-u_k}/4$ about $u_k$ are disjoint. Since
$\delta_k(w)=\norm{w-u_k}^2/2$, their gaps satisfy
$\eta_k\ge s_k/16$, giving \eqref{eq:direction-scale}.
The logarithm in \eqref{eq:off-cap} depends on $A_k$ and
$\eta_k$ only through $R_k$, so no upper growth restriction on
$A_k$ is needed. Thus the same proof gives
\eqref{eq:disk-uniform} and \eqref{eq:disk-fail}.

For large $t$, mixtures give
$\overline F(t)\le\sup_{2A_k>t}q_k$. For each such $k$ put
$y=t/4<A_k/2$. For $t\ge4y_0$ the choice of $A_k$ yields
$2^{k+4}\le L(y)(A_k/y)^{p-1}$, so the deficit of $\mu_k$ in
direction $v$ satisfies $s_k\le L(y)y^{1-p}$. On its large component,
$\langle v,X\rangle-1\ge A_k(3/4-s_k)-s_k>A_k/2$.
Hence $Q_v^L(t/4)\ge q_k$ for every such $k$, proving
\eqref{eq:face-cover} with $C=1$ and $c=1/4$.
\end{proof}

\subsection{Common means, the linear boundary and the companion theorem}\label{sec:common}

We compare two cases of the harmonic-weight criterion with
Theorem~11.1 of the companion preprint. We first derive the
common-mean criterion from the results of this paper.

\Needspace{9\baselineskip}
\begin{corollary}[A common mean]\label{cor:common}
Suppose $\Theta=\{c\}$ in $\R^d$ and $1/2<\alpha\le1$. For each
of the twelve choices in \eqref{eq:cm} and every $\eps>0$,
convergence is equivalent to
$\Ch(\norm{X_1}^{1+1/\alpha})<\infty$. Hence convergence for
one choice at one positive threshold implies convergence for all
choices at every positive threshold.
\end{corollary}
\begin{proof}
Put $q=1+1/\alpha$. At $\alpha=1$ use Corollary~\ref{thm:linear}.
Now suppose $\alpha<1$ and one series converges. Project onto the
vectors $e_j$ of an orthonormal basis. The contraction and lifting
argument in the proof of Theorem~\ref{thm:projection} gives
convergence in each coordinate for the same choice and threshold.
Each projected mean interval is a singleton. Theorem~\ref{thm:scalar}
and Corollary~\ref{cor:moments}(2) give finite radial Choquet
moments of order $q$ in all coordinates. Since
$\norm z\le\sum_j|\langle e_j,z\rangle|$, for $t>0$ we have
\[
 \overline F((d+1)t)\le\sum_{j=1}^d
 \sup_{\nu\in\cD}\nu\{z:|\langle e_j,z\rangle|>t\}.
\]
Integration against $qt^{q-1}\,dt$ and rescaling prove necessity.
Conversely the uniform bound $F_{\boldsymbol\nu,\tau}(x)\le
n\overline F(x/2)$ for large $x$ gives sufficiency by the Tonelli
argument in Proposition~\ref{prop:faces} and Theorem~\ref{thm:plans}.
This direction works for any mean set.
\end{proof}

\emph{Comparison after centering.}
Write $q=1+1/\alpha$ throughout the comparison. For a common mean
$c$, translation by $-c$ preserves all three sampling classes and
identifies $\Delta_j$ with the norm of the centered sum.
The almost-sure conditional-law formulation in the companion
preprint and the Borel strategies here give the same finite
marginals. Indeed, take regular conditional laws, replace their
values outside the closed family on the corresponding null sets
by one fixed member, and extend finite strategies by that law.

In Theorem~11.1 of the companion preprint, take
$p=1/\alpha$ and $t_n=n^\alpha$. For the centered family let
$I_s$ be its radial Choquet moment of order $s$. The condition
$I_{1+p}<\infty$ implies $I_2<\infty$ by splitting the tail
integral at one. For each strategy, conditional centering makes
the cross terms in the expected squared norm vanish, while the
conditional second moment is at most $I_2$. Thus
\[
 \sup_P E_P\Big\|\sum_{i=1}^n(X_i-c)\Big\|
 \le\Big(\sup_P\sum_{i=1}^n E_P\norm{X_i-c}^2\Big)^{1/2}
 \le\sqrt{n I_2}=o(t_n).
\]
Thus both growth conditions of that theorem hold automatically.
The distinction there between some and all positive thresholds
disappears in this setting.

\emph{Centering laws with different means.}
For each $\nu\in\cD$ put $m(\nu)=\int z\,\nu(dz)$,
$T_\nu(z)=z-m(\nu)$ and $\nu^0=(T_\nu)_\#\nu$.
The first-tail condition makes $m$ continuous. Hence
$\cD^0=\{\nu^0:\nu\in\cD\}$ is weakly compact by continuity of
translation. Each $\nu^0$ has mean zero, so the mean set of
$\cD^0$ is $\{0\}$. If $H=\max_{\theta\in\Theta}\norm\theta$
and $\overline F_0$ denotes the centered radial tail, then for $t\ge1$,
\[
 \overline F_0((H+1)t)\le\overline F(t),\qquad
 \overline F((H+1)t)\le\overline F_0(t).
\]
Thus for each $s>0$ the two radial Choquet moments of order $s$
are finite simultaneously. In particular, $I_1<\infty$ for $\cD^0$.
Given a strategy, set
$Y_i=X_i-m(\nu_i)$, where $\nu_i$ is chosen from
the original past. One recovers $X_i=Y_i+m(\nu_i)$ recursively,
so the histories generate the same filtration and the centered
conditional laws are admissible. The centered family need not be
convex, which the companion theorem does not require. Since
$\sum_{i\le j}m(\nu_i)\in j\Theta$, we have
$\Delta_j\le\norm{\sum_{i\le j}Y_i}$. If the radial moment of
order $q$ is finite, the preceding second-moment estimate for
the centered family and the companion theorem give convergence
of the maximal feedback Choquet series at every positive threshold.

\emph{The linear boundary.}
Let $\alpha=1$ and retain the harmonic weight. Put
$D=\operatorname{diam}\Theta$. Under repetitions of any one law
$\nu$, let $w$ be the projection of $S_n$ onto $n\Theta$.
Since $nm(\nu)\in n\Theta$, the triangle inequality gives
\[
 \norm{S_n-nm(\nu)}\le\Delta_n+\norm{w-nm(\nu)}
 \le\Delta_n+nD .
\]
Consequently,
\[
 \bigl(\norm{S_n-nm(\nu)}-(\eps+D)n\bigr)_+
       \le(\Delta_n-\eps n)_+ .
\]
For each $\nu$, applying $T_\nu$ in every coordinate sends
$\nu^{\otimes n}$ to $(\nu^0)^{\otimes n}$. Thus for every $a\in\R$,
\[
 \sup_{\rho\in\cD^0} E_{\rho^{\otimes n}}
          \bigl(\norm{S_n}-a\bigr)_+
 =\sup_{\nu\in\cD} E_{\nu^{\otimes n}}
          \bigl(\norm{S_n-nm(\nu)}-a\bigr)_+ .
\]
For each $\nu$ the two integrals agree with $\rho=\nu^0$.
Taking the supremum over the image requires no injectivity
of $\nu\mapsto\nu^0$.
Use $a=(\eps+D)n$ and the preceding pathwise bound. At each
horizon the centered terminal upper expectation under repetitions
is bounded by the price in any of the twelve original cells at
threshold $\eps n$. Summing with weight $1/n$ gives convergence
for centered repetitions at $\eps+D$ whenever one original
series converges at $\eps$.

Theorem~11.1 of the companion preprint at $p=1$ now gives
$I_2<\infty$. The same necessity follows directly from the
linear-jump argument of Lemma~\ref{lem:bootstrap}, which uses
only repetitions and the first-tail bound and needs no convexity
of $\cD^0$. Bounded translation gives the original radial second
moment. The preceding maximal estimate proves the converse.
This recovers the harmonic case of Corollary~\ref{thm:linear}
for any mean set.

\emph{Other weights at the linear boundary.}
For $\gamma>-2$, Theorem~1.2 of the companion preprint with
$p=1$ and $r=\gamma+3$ concerns maximal probabilities for
centered laws. Its moment order agrees with
Corollary~\ref{thm:linear}. Passing from that bound to
integrated excesses takes an additional step. One can concatenate
independent copies of a nearly optimal feedback block to compare
maximal probabilities at different horizons, then integrate
over the threshold. The proof of Corollary~\ref{thm:linear}
derives the criterion for all twelve cells directly from
the single-jump test.

\emph{Sublinear boundaries.}
If $D>0$ and $\alpha<1$, the term $nD$ cannot be absorbed into
a fixed multiple of $n^\alpha$. Centering can discard the drift
that offsets a jump. In Example~\ref{ex:three} with $\beta>2$,
the radial $q$th moment diverges because
$\int^\infty t^{q-3}(\log t)^{-\beta}\,dt=\infty$ for $q>2$,
yet $\cK_\eps<\infty$ at every positive threshold.

\Needspace{9\baselineskip}
\section{Discussion}\label{sec:discussion}

For the family in Example~\ref{ex:three}, the extra cost of
feedback arises after a target jump. In Example~\ref{ex:pair}
the gain from using more laws arises before the jump, through
the allocation of trials to different heights. For finitely
generated families this gain does not change the convergence
criterion. More generally, suppose that
on each side, at every large horizon, a list of at most $m$ laws
can be chosen so that integrating the maximum of their profiles
above $\eps n^\alpha$ recovers a fixed positive fraction of the
integral of $\Psi$. Bounding this finite maximum by the sum gives
$K_\sigma(\eps n^\alpha,n)\le C m H_\sigma(\eps n^\alpha,n)$.
A useful next question is which conditions on the joint variation
of tails and mean deficits guarantee such a list.

The distinction between a fixed and a moving direction in
Theorem~\ref{thm:projection} also suggests a quantitative question.
For which families can the vector costs in Table~\ref{tab:plans}
be bounded by a fixed multiple of a finite sum of projected costs
at a rescaled threshold, uniformly in the horizon?
The polytope proof supplies such a comparison for every family
with that mean set. Proposition~\ref{prop:faces} instead gives a
criterion for summability for a particular family.

For $1/\alpha-3<\gamma<-1$ the terminal and maximal upper
expectations with one i.i.d.\ law have equivalent series.
For independent products the maximum still involves an entire
list of laws. How many distinct laws are needed to recover the
unrestricted convergence criterion in this range?
Theorem~\ref{thm:number} treats the harmonic weight.

Finally, \citet[Section 6]{ChowLai75} consider a small-boundary
limit for a single all-time maximum of a centered i.i.d.\ walk.
Here the series sums excesses at separate horizons. Even for
Example~\ref{ex:three} with $\beta>2$, the growth of
\eqref{eq:cm} as $\eps\downarrow0$ merits study.

\Needspace{15\baselineskip}
\section*{Version history and formal verification}
\markboth{Version history and formal verification}{}
\addcontentsline{toc}{section}{Version history and formal verification}
The first version appeared as \emph{Feedback and Critical Complete
Moment Convergence under Mean Uncertainty}
(\href{https://hexagonmath.org/2612.12924v1}{Hexagon 2612.12924v1}).
This revision gives the bound in \eqref{eq:lower-schedule} for
any subset of the retained levels, with an explicit limit on the
number of distinct laws. It expands the single-jump and projection
proofs and adds Corollary~\ref{cor:common}. Section~\ref{sec:common}
compares the common-mean and linear-boundary cases with
Theorem~11.1 of the \href{https://hexagonmath.org/2612.12939v1}{companion preprint, version~1}.

\medskip\noindent\textbf{Lean sources.}
The comments for version~1 referred to ancillary files that were
missing from its public source archive. The source package for this
revision includes the Lean~4 project in \texttt{anc/lean/}.
The guide in \texttt{anc/README.json} maps all 22 numbered statements
to their formal counterparts. The tests also cover both tables,
the bound in \eqref{eq:lower-schedule} and the change of variables
for centered repetitions in Section~\ref{sec:common}.

\medskip\noindent\textbf{Verification.}
The project uses Lean~4.36.0 and mathlib~v4.36.0. From the directory
containing \texttt{main.tex}, run \mbox{\texttt{python anc/verify.py -{}-files-only}}
to check the files without Lean. To inspect Corollary~\ref{cor:common}
and its Lean statement, run \mbox{\texttt{python anc/verify.py -{}-show 8.7}}.
After preparing the pinned dependencies as described in the guide,
run \mbox{\texttt{python anc/verify.py}} to build the proofs, run the tests,
audit the axioms and replay the declarations in the Lean kernel.

Some formal
proofs use different arguments from those given here. Checking that
the formal statements express the intended mathematical claims
requires separate review. The project does not depend on the
companion preprint or verify its theorems.

\Needspace{12\baselineskip}
\section*{Declarations}
\markboth{Declarations}{}
\addcontentsline{toc}{section}{Declarations}
\noindent\textbf{Use of AI-assisted tools.}
The author used OpenAI ChatGPT and Codex to organize research notes,
develop and check mathematical arguments, compare related results
and prepare and revise the English manuscript. The mathematical
work included terminal excesses, trial schedules, independent
sampling and the paired example. Codex also assisted with Lean~4
programming and verification. The author takes responsibility
for the mathematical arguments and the text.

\medskip
\noindent\textbf{Funding.} This work was supported by the General Program of Natural Science
Research for Higher Education Institutions of Jiangsu Province
(Basic Science) (Grant No. 25KJD110002).

\medskip\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip\noindent\textbf{Data availability.} No datasets were generated
or analysed in this theoretical study.

\renewcommand{\bibsection}{\section*{References}\markboth{References}{}\addcontentsline{toc}{section}{References}}
\small
\setlength{\bibsep}{.55em plus .08em minus .05em}


\begin{thebibliography}{99}
\raggedright\interlinepenalty=10000

\bibitem[Baum and Katz(1965)]{BaumKatz65}
Baum, L.E., Katz, M.
Convergence rates in the law of large numbers.
\emph{Trans. Amer. Math. Soc.} \textbf{120}, 108--123 (1965).
\url{https://doi.org/10.1090/S0002-9947-1965-0198524-1}

\bibitem[Chow(1988)]{Chow88}
Chow, Y.S.
On the rate of moment convergence of sample sums and extremes.
\emph{Bull. Inst. Math. Acad. Sinica} \textbf{16}, 177--201 (1988).

\bibitem[Chow and Lai(1975)]{ChowLai75}
Chow, Y.S., Lai, T.L.
Some one-sided theorems on the tail distribution of sample sums with
applications to the last time and largest excess of boundary crossings.
\emph{Trans. Amer. Math. Soc.} \textbf{208}, 51--72 (1975).
\url{https://doi.org/10.1090/S0002-9947-1975-0380973-6}

\bibitem[Spitzer(1956)]{Spitzer56}
Spitzer, F.
A combinatorial lemma and its application to probability theory.
\emph{Trans. Amer. Math. Soc.} \textbf{82}, 323--339 (1956).
\url{https://doi.org/10.1090/S0002-9947-1956-0079851-X}

\bibitem[Kiefer and Wolfowitz(1956)]{KieferWolfowitz56}
Kiefer, J., Wolfowitz, J.
On the characteristics of the general queueing process, with
applications to random walk.
\emph{Ann. Math. Statist.} \textbf{27}, 147--161 (1956).
\url{https://doi.org/10.1214/aoms/1177728354}

\bibitem[Foss, Palmowski and Zachary(2005)]{FossPalmowskiZachary05}
Foss, S., Palmowski, Z., Zachary, S.
The probability of exceeding a high boundary on a random time
interval for a heavy-tailed random walk.
\emph{Ann. Appl. Probab.} \textbf{15}, 1936--1957 (2005).
\url{https://doi.org/10.1214/105051605000000269}

\bibitem[Zhang, Zhu and Hou(2026)]{ZhangZhuHou26}
Zhang, S., Zhu, Y., Hou, S.
Single-threshold maximal Baum--Katz characterizations for
$m$-negatively associated random variables.
\emph{AIMS Math.} \textbf{11}, 31814--31832 (2026).
\url{https://doi.org/10.3934/math.20261252}

\bibitem[Feng and Zeng(2022)]{FengZeng22}
Feng, F., Zeng, X.
A complete convergence theorem of the maximum of partial sums under
the sub-linear expectations.
\emph{Filomat} \textbf{36}, 5725--5735 (2022).
\url{https://doi.org/10.2298/FIL2217725F}

\bibitem[Wang and Wang(2023)]{WangWang23}
Wang, M.M., Wang, X.J.
Equivalent conditions of complete convergence and
Marcinkiewicz--Zygmund-type strong law of large numbers for i.i.d.\
sequences under sub-linear expectations.
\emph{Acta Math. Hungar.} \textbf{170}, 330--350 (2023).
\url{https://doi.org/10.1007/s10474-023-01350-6}

\bibitem[Hu and Yang(2026)]{HuYang26}
Hu, C., Yang, F.
On the convergence rates under sub-linear expectation.
\emph{Mathematics} \textbf{14}, 3213 (2026).
\url{https://doi.org/10.3390/math14173213}

\bibitem[Feng(2023)]{Feng23}
Feng, F.
Baum--Katz-type complete and complete moment convergence theorems
for the maximum of partial sums under sub-linear expectations.
\emph{Statist. Probab. Lett.} \textbf{197}, 109818 (2023).
\url{https://doi.org/10.1016/j.spl.2023.109818}

\bibitem[Feng and Huang(2025)]{FengHuang25}
Feng, F., Huang, H.
Baum--Katz-type complete and complete moment convergence theorems
for the maximal weighted sums under the sub-linear expectations.
\emph{Comm. Statist. Theory Methods} \textbf{54}, 5191--5209 (2025).
\url{https://doi.org/10.1080/03610926.2024.2434936}

\bibitem[Feng and Pan(2026)]{FengPan26}
Feng, F., Pan, Z.
Complete convergence theorems for the maximum of weighted sums
under sub-linear expectations.
\emph{Comm. Statist. Theory Methods} \textbf{55}, 6618--6632 (2026).
\url{https://doi.org/10.1080/03610926.2026.2669827}

\bibitem[Xu and Cheng(2021)]{XuCheng21}
Xu, M., Cheng, K.
Convergence for sums of i.i.d. random variables under sublinear expectations.
\emph{J. Inequal. Appl.} \textbf{2021}, paper no. 157 (2021).
\url{https://doi.org/10.1186/s13660-021-02692-x}

\bibitem[Xu and Wang(2026)]{XuWang26}
Xu, M., Wang, W.
Note on the complete moment convergence of maximal partial sums for
moving average process under sublinear expectations.
\emph{AIMS Math.} \textbf{11}, 13090--13109 (2026).
\url{https://doi.org/10.3934/math.2026539}

\bibitem[Wang, Wang and Huang(2026)]{WangWangHuang26}
Wang, M.M., Wang, X.J., Huang, H.W.
Complete moment convergence for arrays of rowwise negatively dependent
random variables under sub-linear expectations.
\emph{Acta Math. Appl. Sin. Engl. Ser.} \textbf{42}, 766--779 (2026).
\url{https://doi.org/10.1007/s10255-024-1153-0}

\bibitem[Pan and Feng(2026)]{PanFeng26}
Pan, Z., Feng, F.
Complete convergence and complete moment convergence for maximal
weighted sums of arrays of rowwise random variables under sub-linear expectations.
\emph{Stoch. Models}, published online (2026).
\url{https://doi.org/10.1080/15326349.2026.2671335}

\bibitem[Guo and Li(2025)]{GuoLi25}
Guo, X., Li, X.
The functional central limit theorem with mean uncertainty under the
sublinear expectation.
\emph{Bernoulli} \textbf{31}, 2226--2250 (2025).
\url{https://doi.org/10.3150/24-BEJ1803}

\bibitem[Fang et al.(2019)]{FangPengShaoSong19}
Fang, X., Peng, S., Shao, Q.-M., Song, Y.
Limit theorems with rate of convergence under sublinear expectations.
\emph{Bernoulli} \textbf{25}, 2564--2596 (2019).
\url{https://doi.org/10.3150/18-BEJ1063}

\bibitem[Li and Hu(2026)]{LiHu26}
Li, X., Hu, M.
Inequalities for independent random vectors under sublinear expectations.
\emph{Electron. Commun. Probab.} \textbf{31}, paper no. 4, 1--8 (2026).
\url{https://doi.org/10.1214/26-ECP756}

\bibitem[Hult et al.(2005)]{HultEtAl05}
Hult, H., Lindskog, F., Mikosch, T., Samorodnitsky, G.
Functional large deviations for multivariate regularly varying random walks.
\emph{Ann. Appl. Probab.} \textbf{15}, 2651--2680 (2005).
\url{https://doi.org/10.1214/105051605000000502}

\bibitem[Peng(2019)]{Peng19}
Peng, S.
\emph{Nonlinear Expectations and Stochastic Calculus under Uncertainty:
with Robust CLT and G-Brownian Motion}. Springer, Berlin, 2019.
\url{https://doi.org/10.1007/978-3-662-59903-7}

\bibitem[Bennett(1962)]{Bennett62}
Bennett, G.
Probability inequalities for the sum of independent random variables.
\emph{J. Amer. Statist. Assoc.} \textbf{57}, 33--45 (1962).
\url{https://doi.org/10.1080/01621459.1962.10482149}

\bibitem[Hoffman(1952)]{Hoffman52}
Hoffman, A.J.
On approximate solutions of systems of linear inequalities.
\emph{J. Res. Natl. Bur. Stand.} \textbf{49}, 263--265 (1952).
\url{https://doi.org/10.6028/jres.049.027}

\end{thebibliography}
\end{document}